\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage[backend=biber,style=alphabetic,sorting=nyt,maxnames=99,giveninits=true,doi=true,url=false,isbn=false,eprint=true]{biblatex}
\AtBeginBibliography{\raggedright}
\DeclareFieldFormat{doi}{\mbox{doi\addcolon\space\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\DeclareFieldFormat{eprint:arxiv}{\mbox{arXiv\addcolon\space\href{https://arxiv.org/abs/#1}{\nolinkurl{#1}}}}
\usepackage{tikz-cd}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\definecolor{links}{RGB}{26,67,112}
\usepackage[colorlinks=true,allcolors=links]{hyperref}
\hypersetup{pdftitle={Fundamental spine localization in finite dimensions},pdfauthor={Chen Chen and Zhenyu Sun},pdfkeywords={diagrammatic sets, higher categories, fundamental spines, double loop objects}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\Map}{Map}
\DeclareMathOperator{\Fun}{Fun}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\fib}{fib}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\colim}{colim}
\DeclareMathOperator{\hocolim}{hocolim}
\DeclareMathOperator{\Mol}{Mol}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\spn}{sp}
\DeclareMathOperator{\Gaunt}{Gaunt}
\DeclareMathOperator{\Cone}{Cone}
\DeclareMathOperator{\Sd}{Sd}
\newcommand{\Cat}{\mathrm{Cat}}
\newcommand{\Dn}{\mathcal D_n}
\newcommand{\Fn}{\mathcal F_n}
\newcommand{\cS}{\mathcal S}
\newcommand{\Nd}{N_{\mathrm d}}
\newcommand{\En}{\mathcal E_n}
\newcommand{\Z}{\mathbb Z}
\newcommand{\BG}{B_{\Gamma}}
\newcommand{\cK}{\mathcal K}
\newcommand{\cM}{\mathcal M}
\newcommand{\cP}{\mathcal P}
\newcommand{\cU}{\mathcal U}
\newcommand{\cC}{\mathcal C}
\newcommand{\cV}{\mathcal V}
\newcommand{\vbar}{\overline V}
\newcommand{\wbar}{\overline W}
\newcommand{\gl}[1]{\mathbin{\#_{#1}}}
\newcommand{\fl}{^{\flat}}
\newcommand{\mk}{^{\mathrm m}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\ssref}[1]{Section~\ref{#1}}
\newcommand{\lref}[1]{Lemma~\ref{#1}}
\newcommand{\pref}[1]{Proposition~\ref{#1}}
\newcommand{\tref}[1]{Theorem~\ref{#1}}
\title{\vspace{-1.2em}Fundamental spine localization in finite dimensions}
\author{Chen Chen and Zhenyu Sun}
\date{December 18, 2026}
\begin{document}
\maketitle

\vspace{-1.2em}
\begin{abstract}
We compare the diagrammatic theory of $(\infty,n)$-categories with the theory presented by complete $\Theta_n$-spaces, for finite~$n$. They are equivalent exactly in dimensions zero and one. The same classification holds after localizing the standard theory at the fundamental spines of molecules, for three definitions of the spine. In dimension one, last-vertex subdivision gives a homotopy inverse to oriented simplex extension. From dimension two onwards, a projection between finite strict $2$-categories is a double loop object in the standard slice but loses this property in the diagrammatic slice. A rigidity argument and two cuts of a single pasting diagram exclude any equivalence. From dimension four onwards, a single spine realizes to a map from a contractible space to a five-sphere. Inverting it forces all spaces of global points to be $4$-truncated.
\end{abstract}
\vspace{-.6em}

\begingroup
\renewcommand{\baselinestretch}{0.88}\small
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

A pair of composable arrows determines a composite up to a contractible space of choices. How much of this principle extends to higher pasting diagrams? One can specify the diagram on each closed atom of a shape, including the composites internal to that atom, and ask for a coherent extension to the whole shape. A fundamental spine records these local data. We ask whether forcing such extensions to exist uniquely up to homotopy recovers the diagrammatic theory of higher categories.

We use complete $\Theta_n$-spaces~\cite{rezk} to present the $\infty$-category~$\Cat_n$ of $(\infty,n)$-categories. Write~$\Dn$ for the $\infty$-category presented by the inductive marked diagrammatic model of Chanavat and Hadzihasanovic~\cite{models}, and~$\cS$ for spaces. Throughout, $n$ is a finite nonnegative integer. For a finite regular directed complex~$P$ of dimension at most~$n$, let~$N(P)$ be the $\Theta_n$-nerve of its strict category of pasting diagrams. Write~$P_x$ for the closed atom generated by a cell~$x$. The inclusions induce the fundamental spine map
\begin{equation*}
 \spn_P\colon\Sp P=\colim_{x\in P}N(P_x)\longrightarrow N(P)\,.
\end{equation*}
We consider three sources for this map. The first is the colimit in space-valued presheaves, the second is the ordinary colimit of discrete presheaves and the third is the image of the second in~$N(P)$. The last two can differ even on arrows (\ssref{sec:spines}).

For each convention let~$\Fn$ consist of the reflections in~$\Cat_n$ of the maps~$\spn_P$ for all molecules~$P$ of dimension at most~$n$, up to isomorphism. The reflective localization~$\Cat_n[\Fn^{-1}]$ exists by presentability~\cite[\S 5.5.4]{htt}. We identify it with the full subcategory of local objects. In the strict setting the analogous localization gives the theory of stricter $n$-categories~\cite{stricter}. Chanavat conjectured that in the homotopical setting it gives~$\Dn$~\cite[p.~5]{pasting}.

\begin{theorem}[Finite dimensions]\label{thm:main}
For each of the three spine conventions,
\begin{equation*}
 \Cat_n[\Fn^{-1}]\simeq\Dn
 \quad\Longleftrightarrow\quad n\in\{0,1\}\,.
\end{equation*}
Before localization one likewise has~$\Cat_n\simeq\Dn$ if and only if~$n\in\{0,1\}$.
\end{theorem}

Two thresholds enter the proof. The two theories can be distinguished in dimension two, whereas a fundamental spine can first change the standard theory in dimension four. In particular, the strict comparison in dimensions at most three~\cite[Theorem 2.66]{stricter} has a different range from its homotopical counterpart.

\paragraph{The comparison before localization.}
The case of spaces was established in~\cite{types,models}. In dimension one we recover the direction of an edge from its two incident flags by inverting the flag at its target. Last-vertex subdivision then gives an inverse up to homotopy to oriented simplex extension. Chanavat and Hadzihasanovic report an obstruction to marked simplicial subdivision in dimension two~\cite[p.~14]{semi}. The possibility of a different comparison remained open, with equivalence expected through dimension three~\cite[p.~4]{stricter}.

Given a map with a section, can one obtain it by looping twice in the slice over its base? An equivalence preserves the answer since it preserves pullbacks. For~$n\ge2$ we construct a map between two finite strict $2$-categories for which the answer is yes in~$\Cat_n$ and no in~$\Dn$ after taking diagrammatic nerves (Corollary~\ref{cor:finite}). The proof has two parts. First, the two test categories, the projection and its section can be recognized intrinsically, up to opposites. This is the role of~\pref{prop:rigidity}. Second, the cut formula of~\lref{lem:cut} would force two calculations of the same relative class to agree on whether it vanishes. One kills a nonzero weight and the other preserves it. The tests use a refinement of a four-dimensional molecule of Hadzihasanovic~\cite[Examples 8.2.18--8.2.20]{comb}. Markings on the test shapes allow us to use it even when~$n=2$.

\paragraph{The comparison after localization.}
The pasting theorems of Campion~\cite{campion} and Chanavat~\cite{pasting} give criteria for strict pastings to compute homotopy colimits. In dimensions at most three, \cite[Corollary 3.19]{pasting} gives the relevant spine equivalences. A filtration by the size of a diagram treats all three conventions together. It uses the subdivision result proved in Appendix~\ref{sec:subdivisions}.

In higher dimensions an obstruction before localization need not survive inversion of the spines. We return to the molecule of~\cite[Comment 3.20]{pasting}, whose spine already fails to be a Segal equivalence. Its two orders of composition share the same total composite. We show that this identification produces a five-sphere on groupoid completion. Inverting this one spine forces the space of maps from the terminal object to any local object to be $4$-truncated, whereas every space occurs in this way in~$\Dn$.

\begin{proof}[Proof of \tref{thm:main}]
By~\pref{prop:low} localization is trivial for~$n\le3$, and both theories in dimension zero are spaces. For~$n=1$ use~\tref{thm:one} and the presentation of~$\Cat_1$ recalled in~\ssref{sec:one}. For every~$n\ge2$, \tref{thm:double} excludes an equivalence before localization, settling also the localized comparison in dimensions two and three. For~$n\ge4$, \tref{thm:high} excludes an equivalence after localization.
\end{proof}

\begin{corollary}[The finite cases of Chanavat--Hadzihasanovic's Conjecture~6.1]\label{cor:conj}
For finite~$n\ge0$, the adjunction
\begin{equation*}
 i_\Delta\colon \mathrm{sSet}^{\mathrm m}
 \ \rightleftarrows\ \mathrm{DgmSet}^{\mathrm m}\colon (-)_\Delta
\end{equation*}
of~\cite[\S 6.1]{models}, from marked simplicial sets with the saturated $n$-complicial model structure to marked diagrammatic sets with the inductive $(\infty,n)$-model structure, is a Quillen equivalence exactly for~$n=0,1$.
\end{corollary}
\begin{proof}
The functor~$i_\Delta$ sends each simplex to the corresponding oriented simplex, with the induced markings. The elementary extensions in~\cite[Definitions 1.19 and 1.21]{or}, used in~\cite[\S 6.1]{models}, include saturation.

For~$n=0$ we spell out the passage to markings noted at the end of~\cite[\S 6.1]{models}. On either side, the map from the minimal marking of the underlying object to the given marking is a trivial cofibration, obtained by marking positive-dimensional cells. On the simplicial side forgetting markings detects and preserves weak equivalences. Indeed the fibrant objects are fully marked Kan complexes, and maps into them modulo marked interval homotopy are ordinary simplicial homotopy classes~\cite[Remark 1.22 and Theorem 1.25]{or}. On the diagrammatic side minimal marking is a left Quillen equivalence by~\cite[Proposition 4.14 and Theorem 4.23]{models}. It preserves and detects weak equivalences between cofibrant objects, hence on all objects. The comparison with minimal markings just given shows that forgetting markings does so as well.

Thus both forgetful functors induce equivalences after passage to the underlying $\infty$-categories, with inverses given by minimal marking. They commute with oriented simplex extension. The unmarked extension is a left Quillen equivalence by~\cite[Corollary 5.8]{models}. The marked extension therefore preserves weak equivalences and induces an equivalence. Since it preserves monomorphisms~\cite[\S 6.1]{models}, this proves the assertion at zero. The case~$n=1$ is~\tref{thm:one}.

For finite~$n\ge2$, the saturated model presents~$\Cat_n$ by Loubaton's comparison~\cite[Theorem 3.3.1.7 and Corollary 3.3.1.8]{loubaton} via the adjunction of Ozornova and Rovelli~\cite{orcomp}. A Quillen equivalence would contradict~\tref{thm:double}.
\end{proof}

For~$n\ge2$ the argument excludes a Quillen equivalence without deciding whether~$i_\Delta$ is left Quillen. The weak models in~\cite[Conjecture 3.82]{semi} involve a separate comparison. We restrict to finite dimensions. For the distinct limit constructions that arise as the dimension tends to infinity, see~\cite{orw}.

\subsection*{Methodology}
Chen Chen developed the main ideas and proofs of the original manuscript. Zhenyu Sun was primarily responsible for its revision. The original argument used last-vertex subdivision, a relative double loop test in dimensions two and three, and the obstruction from global points in higher dimensions.

The revision used OpenAI Codex (GPT-6) to develop the extension of the double loop argument to all finite~$n\ge2$, the pointed comparison in~\lref{lem:cut}, the finite coefficient argument in Corollary~\ref{cor:finite} and the subdivision proof in Appendix~\ref{sec:subdivisions}. Codex also assisted with the comparison of the three spines, the proof of Corollary~\ref{cor:conj}, literature searches, a review of the arguments for possible counterexamples, drafting and editing the manuscript, the figure and the verification script.

The proofs do not depend on computation. The Python script \texttt{anc/verify.py} in the source archive checks finite composition tables and incidences in the pasting diagrams. All inputs are specified in the paper and encoded in the script. No external data or formal proof assistant was used.

\section{Pasting diagrams and their spines}\label{sec:shapes}

\subsection{Cells, diagrams and boundaries}

A single shape will have two uses. In the diagrammatic model we glue its atoms as representable diagrammatic sets. In the standard model we first form the strict category of all pasting diagrams in the shape and then take its nerve. Even for a single atom these constructions serve different purposes.

We use finite regular directed complexes and the conventions of~\cite[\S\S 3.2, 4.2, 5.3]{comb} and~\cite[\S 1]{types}. A closed subcomplex is a downset in the cell poset. The atom~$P_x=\cl\{x\}$ has greatest cell~$x$. We denote the $r$-globe by~$O_r$, the strict category it generates by~$G_r$, and the corresponding representable on~$\Theta_n$ by the same letter~$G_r$ when~$r\le n$.

Molecules are built from atoms by pasting. Write~$\partial_i^-P$ and~$\partial_i^+P$ for the input and output $i$-boundaries, $\partial_iP$ for their union and~$\partial P=\partial_{d-1}P$ for the boundary in dimension~$d$. We take~$\partial_{-1}P=\varnothing$. In~$P\gl p Q$ one traverses~$P$ first. The two copies meet exactly in~$\partial_p^+P=\partial_p^-Q$. At level~$i>p$ the two boundaries of a given sign paste at~$p$. At~$i=p$ the outside boundaries remain, and below~$p$ the boundaries agree. A molecule of dimension~$d$ is \emph{round} if
\begin{equation*}
  \partial_i^-P\cap\partial_i^+P=\partial_{i-1}P\qquad(0\le i<d)\,.
\end{equation*}
The two sides of an atom are round. Conversely, given parallel round molecules~$B,C$ meeting precisely in their common boundary, we write~$B\Rightarrow C$ for the atom obtained by adjoining a new top cell. A \emph{merger} of a round molecule is an atom with the same boundary and a new interior.

For a molecule~$P$ write~$sP,tP$ for its initial and terminal vertices and~$sx,tx$ for those of~$P_x$. Both vertices of a point are the point itself. The initial vertex has no incoming edge and the terminal vertex has no outgoing edge. Indeed this holds for an edge, passes from the sides to an atom of higher dimension and is preserved by pasting. At a $0$-pasting only the joining vertex is shared.

For~$\dim P\le n$ put
\begin{equation*}
 D(P)=\Mol/P,\qquad N(P)=N_{\Theta_n}D(P)\,.
\end{equation*}
A cell of~$D(P)$ is an isomorphism class of local embeddings~$p\colon M\to P$ from a molecule. A local embedding identifies each closed atom with the closed atom of its image. The image of~$p$ is its \emph{support}. Composition takes unions of supports and identities keep the same support. A composite can visit a cell of~$P$ more than once. For a closed~$E\subseteq P$, the subcategory~$D(E)$ consists precisely of diagrams supported in~$E$. We use~\cite[\S\S 1.20--1.30]{pasting} throughout.

\subsection{Marked horns}\label{sub:horns}

For finite~$n$ we use the inductive marked model of~\cite[\S 3.24, Proposition 4.14 and Theorem 4.23]{models} for~$\Dn$. An unadorned shape in this model denotes its diagrammatic set with the markings specified in the discussion. Write~$A\fl$ for the minimal marking, which marks all degeneracies, and~$A\mk$ for the further marking of the top cell of a positive-dimensional atom. A marked complex is obtained by gluing its atoms along their boundaries and then adding the markings~\cite[Lemmas 2.3--2.4 and Proposition 2.6]{types}, \cite[Corollary 2.28]{models}. In particular a union of two closed pieces with induced markings is a pushout along monomorphisms. These are cofibrations, so the pushout is a homotopy pushout.

Let~$A$ be a $(k+1)$-atom. Delete its top and a facet~$x$ to obtain a horn~$\Lambda$. For~$k>0$ denote by~$Q$ the side containing~$x$ and by~$P$ the other side. In a \emph{marked horn} the top is marked and~$Q$ has a decomposition
\begin{equation}\label{eq:context}
 W_0=A_x,\qquad W_i=L_i\gl{i-1}W_{i-1}\gl{i-1}R_i\quad(1\le i\le k),\qquad W_k=Q\,,
\end{equation}
where~$\dim L_i,\dim R_i\le i$ and all their $i$-cells are marked. The facet~$x$ is marked exactly when all $k$-cells of~$P$ are marked. For~$k=0$ the horn is one endpoint of a marked edge. These conditions apply to the shape, whose labels may carry additional markings. See~\cite[Definition 3.12]{models} and~\cite[Definition 2.72]{semi}. All such horn inclusions are weak equivalences.

Without the marking conditions, one obtains~\eqref{eq:context} by following the leaf~$x$ in a pasting tree of~$Q$ and ordering the successive contexts by interchange~\cite[Remark 3.2 and Lemmas 3.3, 3.5]{equiv}. Applying this to the identity diagram keeps the pieces in~$Q$. An unused pair can be taken to be the two $(i-1)$-boundaries of~$W_{i-1}$. In particular, if~$k\ge2$, all cells in dimensions at least two are marked, and~$x$ has the same endpoints as~$Q$, then the horn is admissible. The endpoint property forces~$L_1,R_1$ to be points, and all higher marking conditions hold.
\subsection{Three versions of the fundamental spine}\label{sec:spines}

For a finite regular directed complex~$P$ of dimension at most~$n$ we compare
\begin{equation}\label{eq:spineversions}
  \Sp^h P\longrightarrow \Sp^{\mathrm{set}} P
  \longrightarrow \Sp^{\mathrm{im}} P\longrightarrow N(P)\,.
\end{equation}
The first two terms are the colimits of~$x\mapsto N(P_x)$ in space-valued and set-valued presheaves, respectively. The third is the image of the second in~$N(P)$. The distinction between the set-valued colimit and its image is visible on arrows. For example, take a path~$ab$ of two edges and paste two $2$-atoms~$f\Rightarrow ab$ and~$ab\Rightarrow g$ along this path. Both atoms supply the composite~$ab$ as a single arrow. Any zigzag identifying the two representatives would have to pass through cells whose closed atoms contain the entire path. There are only two such cells, the incomparable tops of the two atoms. Thus the representatives stay distinct in the ordinary colimit and coincide in the nerve. This is why we distinguish the colimit in~\cite[Def.~3.1]{pasting} from the subpresheaf in~\cite[Rem.~3.2]{pasting}.

We will compare the three sources by a single filtration. Its strata are indexed by individual pasting diagrams, with multiplicities determined by support. This separates the ambiguity in the colimit from the question of which diagrams have contractible spaces of subdivisions. A \emph{Segal equivalence} is a map inverted by reflection to Segal $\Theta_n$-spaces, before imposing completeness. Write~$y\theta$ for a representable on~$\Theta_n$. We identify a shape~$\theta$ with its globular sum. Its principal cell is the composite of the entire sum. For a section~$u\colon y\theta\to N(P)$, the image of that cell is the \emph{principal diagram} of~$u$, represented by a local embedding~$p\colon M\to P$ of a molecule. Its support is~$p(M)$. Here and below we discard identity extensions when taking the dimension of a diagram.

By~\cite[Cor.~1.43, Prop.~2.30 and Cor.~2.37]{pasting} the section factors uniquely up to unique isomorphism as
\begin{equation}\label{eq:activefactor}
  y\theta\xrightarrow{e} y\eta\xrightarrow{a} N(M)\xrightarrow{N(p)} N(P)\,.
\end{equation}
Here~$e$ is a collapse and~$a$ is a nondegenerate active monomorphism. Activity means that the principal diagram in~$M$ is~$\id_M$. To see the roles of the factors, first lift the section actively along its principal diagram~$p$, then apply the Eilenberg--Zilber decomposition to this lift. Collapses are active, so the reduced section remains active. It preserves the dimensions of the generating globes by~\cite[Lemma 2.34]{pasting} and is monic by the following lemma. For maps between shapes the last factor is an embedding of a globular sum, called an inert map. Call the union of all proper inert images in~$y\eta$ the presheaf~$I\eta$. Its sections are exactly the nonactive maps to~$\eta$.

\begin{lemma}\label{lem:inert}
An active map~$a\colon y\eta\to N(M)$ preserving the dimensions of the maximal generating globes is monic. For such~$a$, in particular for~\eqref{eq:activefactor}, precomposition by~$v\colon y\xi\to y\eta$ gives a principal diagram in~$M$ which is an embedding, proper exactly when~$v$ is nonactive. If~$\eta$ is not a globe, then~$I\eta\to y\eta$ is a Segal equivalence.
\end{lemma}

\begin{proof}
First recall that for~$i<\dim T$ the two $i$-boundaries of a molecule~$T$ have dimension~$i$~\cite[Lemma 3.3.8]{comb}. Each has an $i$-cell absent from the other. This holds for atoms by roundness. In a reduced pasting at~$h<i$ such a cell survives from a factor of dimension greater than~$i$. At~$h=i$ take an outside cell of the first factor absent from the seam, and dually for the last factor. At~$h>i$ use the common lower boundaries of the factors.

We show by induction that the cells of~$\eta$, ignoring identity extensions, map to distinct embedded diagrams of the same intrinsic dimensions. For a globe these are the principal cell and its iterated faces. Otherwise write~$\eta$ as the $k$-fold suspension of~$[r](\eta_1,\ldots,\eta_r)$ with~$r\geq2$. Here~$\Sigma$ denotes suspension. The blocks~$\Sigma^{k+1}\eta_i$ compose along dimension~$k$. Their principal images exhibit~$M$ as the corresponding pasting since their composite represents~$\id_M$. Thus each block gives an active map into its own embedded piece, preserving the dimensions of the maximal generators. Apply induction to each block.

A cell of intrinsic dimension above~$k$ is a composite over consecutive blocks, with one entry from each, by the wreath description of~$\Theta_n$~\cite[Example 2.24]{pasting}. Each entry has intrinsic dimension above~$k$ and is extended by identities if needed. It spans both $k$-ends of its block. Thus the images meet successively in the full gluing boundaries, giving an embedding. Its support recovers the interval by the blocks in which it contains cells above~$k$. Intersecting with each of those blocks recovers the entire entry, since all intersections with adjacent blocks are already included in the entry. The $k$-interfaces, including the outside ends, are distinct because any two bound a nonempty interval of dimension greater than~$k$. Below~$k$ the two faces at each level are distinct by the first paragraph. This proves the induction and monicity.

Apply this to the image of the principal cell of~$\xi$. If that image is all of~$M$, monicity of~$a$ forces~$v$ to take the principal cell to that of~$\eta$, allowing identity extensions. The converse follows by composition.

The homotopy colimit of~$y\rho$ over proper inert subshapes~$\rho\subsetneq\eta$ is~$I\eta$. Indeed, each section in the union has a least such subshape by active--inert factorization. In this colimit replace each~$y\rho$ by its Segal core, the homotopy colimit of the globes~$y\rho_x$ over~$x\in\rho$. This is a Segal equivalence by iterated globular gluing. The resulting indexing poset of pairs~$(\rho,x)$ projects finally to the cell poset of~$\eta$, since it has the left adjoint~$x\mapsto(\eta_x,x)$. Here every closed globe is proper because~$\eta$ is not a globe. The resulting map is the Segal core map of~$\eta$.
\end{proof}

For a molecule~$V$ let~$r(V)$ be its frame dimension, the largest dimension of an intersection of two distinct maximal closed atoms, with value~$-1$ for an atom. A submolecule is a piece obtained by iteratively taking factors in pastings. We include the whole molecule and allow unit pastings, so both signed boundaries at each level are submolecules~\cite[\S 4.1]{comb}. The maximal $k$-flow graph of~$V$ has vertices the maximal cells of dimension greater than~$k$ and arrows from~$x$ to~$y$ when a $k$-output cell of~$x$ is a $k$-input cell of~$y$. We follow~\cite[Definition 8.1.1]{comb}. For every~$V\sqsubseteq M$ we test the graph at~$r(V)$. Keeping the index fixed at~$r(M)$ as in the formula of~\cite[Definition 2.15]{pasting} gives a different test. We will see the distinction in~\ssref{sec:sphere}.

\begin{lemma}\label{lem:atomcolim}
Suppose that for every local embedding~$M\to P$ of a molecule and every submolecule~$V\sqsubseteq M$, the maximal $r(V)$-flow graph of~$V$ is acyclic. Then every map in~\eqref{eq:spineversions} is a Segal equivalence.
\end{lemma}

\begin{proof}
For a support~$S\subseteq P$ write~$J_S=\{x\in P\mid S\subseteq P_x\}$. Above a section of~$N(P)$ with support~$S$, the four terms of~\eqref{eq:spineversions} have respective fibres
\begin{equation*}
  BJ_S,\qquad \pi_0 BJ_S,\qquad
  \begin{cases}* & J_S\ne\varnothing,\\ \varnothing & J_S=\varnothing,\end{cases}
  \qquad *\,,
\end{equation*}
where~$B$ denotes the classifying space. Indeed, the section factors through~$N(P_x)$ uniquely when~$x\in J_S$, and each colimit is computed objectwise. Restriction to a smaller support~$T$ uses~$J_S\subseteq J_T$. Write~$W(S)$ for any one of the four weights above and~$Y_W$ for the associated presheaf.

\emph{The filtration.} Filter~$Y_W$ by the number of cells of the domain of the principal diagram, counting repetitions in its image. By~\eqref{eq:activefactor} and~\lref{lem:inert} restriction never increases this number. Write~$Y_{W,m}$ for the stage with at most~$m$ cells. Choose representatives~$p\colon M\to P$ with~$m$ cells in~$M$. For each~$p$ let~$A_M^+$ be the poset of nondegenerate active sections~$a\colon y\eta\to N(M)$ ordered by factorization. Its least element is the principal globe~$\mu_M\colon G_{\dim M}\to N(M)$. For a nonatom put~$A_M=\Sd M=A_M^+\setminus\{\mu_M\}$. Its contractibility follows from~\pref{prop:contract} in the appendix, proved with the above convention on frame dimension. Compare~\cite[Theorem 2.52]{pasting}. For an atom put~$A_M=A_M^+=\{\mu_M\}$. Indeed, a nonglobular sum would give a nonunit splitting of~$M$, since a monomorphism preserves nonidentity cells.

The passage from~$Y_{W,m-1}$ to~$Y_{W,m}$ is the homotopy pushout along the coproduct, over these~$p$, of the maps
\begin{equation}\label{eq:subdivisionattach}
  W(p(M))\times\hocolim_{a\in A_M} I\eta
  \longrightarrow W(p(M))\times\hocolim_{a\in A_M}y\eta\,.
\end{equation}
Indeed, the transition maps preserve the inert unions by~\lref{lem:inert} applied to both sections in a factorization. The attaching maps are induced by~$N(p)a$ and restriction of weights. On~$I\eta$ the principal diagram factors through a proper embedded part of~$M$, hence belongs to the preceding stage even if its support in~$P$ is unchanged.

To verify the pushout, evaluate at~$\xi$ and take fibres over the discrete set~$N(P)(\xi)$. Over an old section the two sides of~\eqref{eq:subdivisionattach} agree, since every lift must be nonactive. Over a new section with principal diagram~$p$, only its own summand contributes and the left fibre is empty.

\emph{The new fibre.} By uniqueness in~\eqref{eq:activefactor} and rigidity of molecules~\cite[Corollary 3.4.12]{comb}, the section has a unique active lift~$q\colon y\xi\to N(M)$ along~$p$. Indeed, an active lift exhibits the same principal diagram with its domain identified with~$M$. There is at most one such identification, even when two cells in~$M$ have the same image in~$P$. The right fibre is~$W(p(M))$ times the classifying space of the category of factorizations~$q=av$, with~$a\in A_M$. Write~$q=a_0e_0$ in reduced form, using the Eilenberg--Zilber decomposition of a section~\cite[Remark 2.31 and \S 2.32]{pasting}. In any such factorization~$v$ is active by~\lref{lem:inert}, so it factors as a collapse followed by an active monomorphism. Composing the latter with~$a$ gives a monomorphism and hence a nondegenerate section, so the collapse is~$e_0$ up to unique isomorphism. If~$a_0\in A_M$, the factorization~$a_0e_0$ is therefore initial. Otherwise~$a_0=\mu_M$ and each~$a$ admits exactly one factorization of~$q$ through it, given by its principal cell and~$e_0$. The category is then~$\Sd M$. In both cases the classifying space is contractible, proving the pushout claim.

\emph{Comparison.} For nonatoms all shapes in~\eqref{eq:subdivisionattach} are nonglobular. Thus the map is a Segal equivalence by~\lref{lem:inert}, since reflection preserves colimits, including copowers by spaces. For atoms~$p(M)=P_x$ for a cell~$x$, and~$x$ is initial in~$J_{P_x}$. All four weights are then contractible. Consequently one may first attach the atomic summands, which agree up to equivalence for the four filtrations, and then the nonatom summands, which give Segal equivalences. Induction from the empty stage and passage to the colimit prove the lemma.
\end{proof}

\begin{proposition}\label{prop:low}
For~$0\leq n\leq3$ the functor~$\Cat_n\to\Cat_n[\Fn^{-1}]$ is an equivalence for each of the three spine conventions. For~$n=0$ the localized category is equivalent to~$\mathcal D_0$.
\end{proposition}
\begin{proof}
Local embeddings preserve dimension. Take~$V\sqsubseteq M$ as in~\lref{lem:atomcolim}, so~$\dim V\leq\dim M\leq3$. By~\cite[Theorem 8.4.11]{comb} every such~$M$ is frame-acyclic, which is exactly the hypothesis on its submolecules. Now apply~\lref{lem:atomcolim} and use that completion preserves Segal equivalences. In dimension zero both theories present spaces by~\cite[Proposition 4.14, Theorem 4.23 and Corollary 5.8]{models}.
\end{proof}
\section{Dimension one and the last vertex}\label{sec:one}

A flag of cells records the order in which they are incident. To recover direction from such flags we invert the flag from the terminal vertex of each atom to its top. For an edge~$e\colon s\to t$, for instance, subdivision gives~$s\to e\leftarrow t$ with the second arrow inverted. The main point is that this prescription also respects equations in which the unknown occurs inside a larger pasting diagram.

Let~$\cK$ be the saturated $1$-complicial model structure on marked simplicial sets and~$\cM$ the inductive marked diagrammatic model for~$n=1$. Let~$L=i_\Delta$ send a simplex to the corresponding oriented simplex and extend by colimits with the induced markings.

\begin{theorem}\label{thm:one}
The adjunction~$L\colon\cK\rightleftarrows\cM\colon(-)_\Delta$ of~\cite[Conjecture 6.1]{models} is a Quillen equivalence.
\end{theorem}

We construct a subdivision~$S\colon\cM\to\cK$ and an auxiliary functor~$H\colon\cM\to\cM$. The comparisons will be natural weak equivalences
\begin{equation*}
  SL\longrightarrow\id_{\cK},\qquad LS\longrightarrow H\longleftarrow\id_{\cM}\,.
\end{equation*}
To use these comparisons we must first show that subdivision preserves weak equivalences.

\subsection{The Quillen adjunction}

In both models one may mark all cells above dimension one by triviality extensions. Thus a map is a weak equivalence if it becomes one after this operation on its source and target.

We recall the generator test we use. For a colimit-preserving functor preserving monomorphisms it suffices to check that the generating anodynes, including the required cylinder operations, go to weak equivalences. Indeed their images are then trivial cofibrations, as are the images of their cellular composites. For a weak equivalence~$f$, follow~$f$ by an anodyne fibrant replacement of its target and factor the composite as an anodyne cellular map followed by a map lifting against the generators. The latter is a fibration since its target is fibrant, hence a trivial fibration. A trivial fibration has a section, and the section composed with the projection is homotopic to the identity by lifting against the boundary of a cylinder. The images of the two cylinder endpoints have the same inverse in the homotopy category, induced by the cylinder projection. The functor therefore sends the trivial fibration to a weak equivalence. Two-out-of-three removes the fibrant replacement. See~\cite[\S\S 1.7--1.14]{models}.

For the cylinder construction, marked simplicial sets are the separated presheaves on~$t\Delta$ for the covers generated by the marking maps. For~$m\ge1$, separation for the sieve generated by~$[m]\to[m]_t$ is precisely injectivity of the map from markings to simplices in~\cite[Notation 1.1 and Definition 1.9]{or}. Every nonidentity arrow into~$[m]_t$ factors through this marking map, so the sieve pulls back to the maximal sieve along each such arrow. A cellular model consists of minimally marked boundary inclusions together with the maps marking a top simplex. One first attaches the underlying simplices and then adds the required markings.

In~$\cK$ we use the elementary extensions of~\cite[Definition 1.19]{or}. The marked interval endpoints are elementary and the necessary pushout products are anodyne by~\cite[Proposition 1.26]{or}. For clarity, the marked interval gives a cylinder in the model of~\cite[Theorem 1.25]{or}. Products with any object preserve trivial cofibrations by cartesianness, and the two ends together give a monomorphism. All objects are cofibrant. Thus maps to fibrant objects modulo interval homotopy compute morphisms in the homotopy category, so bijectivity on these classes detects weak equivalences by Yoneda. The cylinder construction of~\cite[Theorem 1.14]{models} from the elementary extensions has the same fibrant objects and the same test. In~$\cM$ we use~$\operatorname{an}(J_{\mathrm{ind}})$ as in~\cite[\S 3.24 and proof of Lemma 4.8]{models}.

A marked simplicial set presents in~$\Cat_1$ the localization of its underlying simplicial set at its marked edges. To see this, fibrant targets are quasi-categories with the equivalences marked in dimension one and all higher simplices marked~\cite[Remark 1.22]{or}. Maps to them modulo marked interval homotopy are precisely diagrams inverting the marked edges modulo natural equivalence. This agrees with the marked categorical model over a point~\cite[\S\S 3.1.3--3.1.5]{htt}. In more detail, forgetting markings above dimension one and marking all higher simplices give inverse functors after passage to the underlying $\infty$-categories. The interval test just described detects weak equivalences on both sides and the unit is a composite of triviality extensions. For each target, restriction identifies the functor category out of the localization with the full subcategory of diagrams carrying the prescribed edges to equivalences. Indeed the universal property on spaces of diagrams also applies with target~$\Fun(K,\cC)$ for any~$K$, and equivalences in this functor category are detected pointwise.

\begin{lemma}\label{lem:L}
The functor~$L$ is left Quillen.
\end{lemma}
\begin{proof}
It preserves monomorphisms~\cite[\S 6.1]{models}. After adding all higher markings, a complicial horn on an $m$-simplex gives a diagrammatic marked horn. For~$m\ge3$ an inner missing facet has both endpoints of the simplex. For the first or last facet the only possible nontrivial $1$-context is the edge~$01$ or~$(m-1)m$, respectively, already marked. Paths in an oriented simplex strictly increase the vertex index. For~$m=2$ the missing edge is unmarked and at least one edge of the opposite side is unmarked in each of the three horns. For~$m=1$ one has an endpoint of a marked edge.

Let~$X$ be fibrant in~$\cM$. The inner horn argument makes~$X_\Delta$ a quasi-category. The outer triangle horns with degenerate long edge exhibit a marked edge as invertible in its homotopy category. The long edge of the shape may be left unmarked even when its label is degenerate. Conversely an invertible edge has inverse triangles with degenerate long edges~\cite[Remark 1.4.6.6]{kerodon}. The walking pair of invertors requires two specified orientations. To reverse a triangle, paste it to a fresh, oppositely directed triangle along the two-edge path. The outside edges are distinct copies of the same labelled edge. They meet only at their endpoints, so the pasted side is round. Use a $2$-globe labelled by the identity on the edge as the other side of a $3$-atom. Omitting the fresh triangle gives a marked horn by~\eqref{eq:context}. A filler supplies the reversed triangle. The inverse extension of~\cite[\S\S 3.16--3.19]{models} now marks the given edge. Thus~$X_\Delta$ is fibrant in~$\cK$.

The remaining elementary extensions only add markings. By adjunction, restriction along their images gives bijections on ordinary maps to every such~$X$. These bijections descend to homotopy classes. Indeed a homotopy with the two endpoints already extended extends across the new markings since the two-endpoint cylinder product with an entire marking extension is an identity~\cite[Lemma 4.5]{models}. Apply the weak equivalence test of~\cite[Theorem 1.14]{models}.
\end{proof}

\subsection{Subdivision and cocones}

For an atom~$A$, let~$SA$ be the ordinary nerve of its cell poset. Mark the edges~$x<y$ with~$tx=ty$. For each marked original edge~$e$ mark also~$se<e$. Include the ordinary degeneracies and no further markings. Cartesian maps of atoms preserve terminal vertices of closed atoms. A collapsed edge sends both flags to degeneracies. Thus we may left Kan extend the minimally marked construction and then add the source flag for each marked edge. This defines a colimit-preserving functor~$S$ since marking an edge that becomes degenerate adds nothing in the quotient. On finite complexes the formula still uses the face poset, as each chain lies in the closure of its largest cell. Subdivision takes boundary inclusions and marking generators to monomorphisms, hence preserves monomorphisms by~\cite[Lemma 3.20]{models}.

Write~$B(P)$ for the $\infty$-category presented by~$SP$. Unions of closed complexes become pushouts in~$\Cat_1$, since the marked nerves give ordinary pushouts along cofibrations. For~$F\colon B(P)\to\cC$ and~$z\in\cC$ write
\begin{equation*}
 \Cone_z(P,F)=\Map_{\Fun(B(P),\cC)}(F,\operatorname{const}_z)\,.
\end{equation*}
These spaces take such unions to pullbacks for a fixed diagram and its restrictions. Indeed functor categories turn colimits in the source into limits, and mapping spaces commute with limits of $\infty$-categories.

\begin{lemma}\label{lem:terminal}
The vertex~$tP$ is terminal in~$B(P)$ for every marked molecule~$P$. A diagram on~$B(A)$ for a positive-dimensional atom~$A$ is a diagram on~$B(\partial A)$ with a cocone whose leg at~$tA$ is an equivalence. For a marked edge require also the leg at~$sA$ to be an equivalence.
\end{lemma}
\begin{proof}
The face nerve of~$A$ is the right cone on that of~$\partial A$. For fixed tip~$z$ the join--slice adjunction describes such diagrams by diagrams in~$\cC_{/z}$. Indeed~$\Fun(K,\cC_{/z})\simeq\Fun(K,\cC)_{/\operatorname{const}_z}$ and the forgetful functor from a slice detects equivalences. Thus a cocone on the boundary descends through localization whenever its underlying diagram does, by the universal property of localization on functor categories. If~$tx=tA$ then~$tA\le x$, so inverting the legs~$tA\to x$ and~$tA\to A$ also inverts~$x\to A$. This proves the asserted description.

In the poset the transformation from the identity to the constant functor at the top descends through localization. Its component at the top is the identity, so naturality contracts each mapping space into the top to the indicated arrow. The inverted flag from~$tA$ identifies it with this terminal object.

In general terminality of~$tP$ is equivalent to evaluation inducing equivalences
\begin{equation*}
 \Cone_z(P,F)\ \xrightarrow{\sim}\ \Map_{\cC}(F(tP),z)
\end{equation*}
for all~$F,z$. In the converse direction take~$F=\id$ and lift the identity of~$tP$ to get the same contraction. For~$P=P_1\gl i P_2$ the cocone space is a pullback. If~$i>0$, both pieces and their interface have the same terminal vertex. For~$i=0$ the interface is the terminal vertex of~$P_1$, leaving the cocone space of~$P_2$. Induction proves the assertion.
\end{proof}

\begin{lemma}\label{lem:cocone}
In~\eqref{eq:context} suppose~$k>0$ and set~$Q'=Q\setminus\{x\}$. For a diagram on~$B(Q')$, restriction induces an equivalence
\begin{equation*}
  \Cone_z(Q',F)\longrightarrow \Cone_z(\partial Q,F|_{\partial Q})\,.
\end{equation*}
In particular~$tA$ is terminal in~$B(\Lambda)$.
\end{lemma}
\begin{proof}
Give every piece the induced markings. Put~$D_0=\varnothing$ and~$D_i=L_i\cup R_i$. The two unions to compare are
\begin{align*}
 D_i &=L_i\cup_{D_{i-1}} R_i\,,\\
 \partial_{i-1}W_i
 &=\partial_{i-1}^-L_i\cup_{\partial_{i-2}W_{i-1}}\partial_{i-1}^+R_i\,.
\end{align*}
For the first, $L_i$ and~$R_i$ meet where their attaching boundaries in~$W_{i-1}$ meet. For~$i=1$ the intersection is empty. For~$i>1$ these boundaries are~$\partial_{i-1}^{\pm} A_x\cup D_{i-1}$. Indeed all preceding pastings have index less than~$i-1$, and each pair of contexts contains the preceding pair in the union of its attaching boundaries. The two pieces from~$A_x$ meet in~$\partial_{i-2} A_x\subseteq D_{i-1}$. For the second union, the outer $(i-1)$-boundaries persist through all later pastings. They are the boundaries of the round~$Q$, so their intersection is~$\partial_{i-2} W_{i-1}$. This uses roundness only for~$Q$ and~$A_x$.

For~$i=1$, both paths~$L_1,R_1$ are fully marked. Restricting to the first vertex of~$L_1$ and last vertex of~$R_1$ induces equivalences, also for paths of length zero. For~$i\ge2$ each outside piece in the first union shares its terminal vertex with the corresponding piece in the second. Apply~\lref{lem:terminal} to the outside terms of the cocone pullbacks and induction to the intersection. This proves the comparison at each stage. Finally~$D_k=Q'$ since the two attaching boundaries of~$W_{k-1}$ together contain everything except~$x$. For~$\Lambda=P\cup_{\partial Q}Q'$ the cocone space therefore reduces to that of~$P$, whose terminal vertex is~$tA$.
\end{proof}

\begin{proposition}\label{prop:S}
Subdivision preserves weak equivalences.
\end{proposition}
\begin{proof}
First consider a marked horn. For~$k=0$ both endpoints become equivalent to the subdivided marked interval. For~$k>0$ fix a diagram~$F$ on~$B(\Lambda)$ with values in an arbitrary $\infty$-category~$\cC$. We compute the homotopy fibre over~$F$ of restriction on spaces of diagrams. By~\lref{lem:terminal} an extension amounts to a cocone on the boundary of~$A$ with invertible leg at~$tA$. Restrict first to~$\Lambda$. By~\lref{lem:cocone}, the space of choices, including the tip~$z$, is the space of equivalences out of~$F(tA)$ with variable target. This is contractible, with the identity as base point.

Over each choice the remaining fibre is the space of extensions across~$A_x$ of the resulting diagram on~$\partial A_x$ in~$\cC_{/z}$. Its value at~$tx$ is terminal there, because the marked path~$R_1$ connects~$tx$ to~$tA$. By~\lref{lem:terminal} an extension is a cocone in that slice with invertible leg at~$tx$. Its tip must therefore be terminal. Terminal objects form a contractible space, and for each such tip the space of cocones is contractible since the constant diagram at it is terminal. If~$k=1$ and~$x$ must be marked, the marked paths~$L_1$ and~$P$ make the value at~$sx$ terminal as well. Thus the extra condition is automatic. Both successive fibres are contractible, proving the horn assertion.

Triviality extensions do not change~$S$. An inverse extension affects it only in dimension one. For an edge the source flag followed by the inverse of the terminal flag represents its arrow. In a $2$-atom the two paths represent the same arrow in the homotopy category by terminality of the last vertex. Degenerate edges give identities. These path equations persist under the maps from the witnessing atoms to the walking pair, even when vertices are identified. The two witnesses in the walking pair of invertors thus give left and right inverse equations, so all three newly marked arrows already represent equivalences.

Finally the endpoint products with boundary generators are marked horns. For the product with a marking generator the only case affecting~$S$ is a marked square in dimension two. Both vertical edges and one horizontal edge are marked~\cite[Remark 3.22]{models}. Equality of the two paths in the homotopy category makes the remaining edge invertible. The two-endpoint product takes marked horns to marked horns and entire marking extensions to identities~\cite[Lemmas 4.5--4.8]{models}. This exhausts the generator test.
\end{proof}
\subsection{Joining a molecule to a simplex}

We next compare an atom with its flags inside one larger complex. The local calculation needed for this comparison concerns the directed join~$\star$. Its unit is the empty complex. We use its face rule, preservation of inclusions and binary unions, and closure of atoms under joins~\cite[\S 7.4]{comb}. Besides the original cells, $P\star\tau$ has mixed cells~$(u,\rho)$ for~$u\in P$ and a nonempty face~$\rho$ of~$\tau$, of dimension~$\dim u+\dim\rho+1$. Their endpoints are~$su$ and~$t\rho$. In this and the next subsection every diagrammatic cell of dimension at least two is marked.

\begin{lemma}\label{lem:join}
Let~$P$ be a molecule with unmarked edges, $t=tP$ and~$\tau$ a nonempty oriented simplex. Give the domain the induced markings. The inclusion
\begin{equation}\label{eq:join}
 (P\star\partial\tau)\cup(\{t\}\star\tau)\longrightarrow P\star\tau
\end{equation}
is a weak equivalence if, for a point~$\tau$, the only mixed edge allowed to be marked is the one from~$t$. For~$\dim\tau>0$, the markings of the mixed edges and the edges of~$\tau$ are arbitrary.
\end{lemma}
\begin{proof}
Induct on dimension, treating atoms first in each dimension and then pasting trees. For a vertex the map is the identity. For an edge~$s\to t$ it omits the top and~$\{s\}\star\tau$. When~$\tau$ is a point this is the triangle missing its long edge, unmarked as required since~$s\to t$ is unmarked. Otherwise the missing facet has both endpoints of the joined atom and dimension at least two. Apply~\eqref{eq:context}.

We record the pasting step whenever the assertion holds for both pieces and their interface. For~$P=P_1\gl0P_2$ attach~$P_2\star\tau$ first and then~$P_1\star\tau$ using their shared vertex~$tP_1$. For~$P=P_1\gl i P_2$ with~$i>0$ the pieces and the interface~$J$ have last vertex~$t$. After adjoining~$P_1\star\tau$, the part of the second join already present is
\begin{equation*}
 (P_2\star\partial\tau)\cup(J\star\tau)\,.
\end{equation*}
Its inclusion from the domain of~\eqref{eq:join} for~$P_2$ is a pushout of~\eqref{eq:join} for~$J$. Its inclusion into~$P_2\star\tau$ is thus a weak equivalence by two-out-of-three. All these pushouts are along monomorphisms and the induced markings satisfy the hypotheses.

Consider a $d$-atom~$A=(B\Rightarrow C)$ with~$d\ge2$. If~$C$ is an atom, attach~$B\star\tau$ by the lower-dimensional assertion. Then attach~$A\star\tau$ missing~$C\star\tau$. The omitted facet has dimension at least two and both endpoints of the join. The same argument applies if~$B$ is an atom.

For general~$B,C$, take a fresh parallel $(d-1)$-atom~$G$ and form
\begin{equation*}
 a\colon B\Rightarrow G,\qquad b\colon G\Rightarrow C,\qquad
 M=a\gl{d-1}b,\qquad T\colon M\Rightarrow A\,.
\end{equation*}
The outside boundaries~$B,C$ of~$M$ meet in their common boundary and the lower boundaries are unchanged, so~$M$ is round. Its intersection with~$A$ is~$B\cup C$. Give~$T$ no new marked edges. The single-atom-side argument applies to~$a,b$, and the pasting step gives the assertion for~$M$. Now apply the single-atom-side argument to~$T$ with single side~$A$. This uses only the result just proved for~$M$.

It remains to descend from~$T$ to~$A$. They have the same vertices. To pass from~$A\star\tau$ to~$T\star\tau$, for each face~$\rho$ of~$\tau$ in order of increasing dimension, starting with the empty face, adjoin~$a\star\rho$ missing~$G\star\rho$, then~$T\star\rho$ missing~$b\star\rho$. Every other face has already appeared. The omitted facets have the required endpoints. When~$d=2$ and~$\rho=\varnothing$, the omitted edge~$G$ is unmarked and the opposite path~$B$ has unmarked edges. On the domains of~\eqref{eq:join} the same attachments run over proper faces only, including the empty face, retaining~$\{t\}\star\tau$. Both comparison maps are weak equivalences, which finishes the induction.
\end{proof}

\subsection{Two filtrations of a common complex}

Give each cell~$x$ of a finite complex~$P$ a new vertex~$b_x$. Write~$\sigma=(x_0<\cdots<x_r)$ also for the oriented simplex on~$b_{x_0},\ldots,b_{x_r}$. Let~$F(P)$ consist of the nonempty flags. Inside~$P\star F(P)$ take the closed subcomplex
\begin{equation}\label{eq:H}
 H(P)=P\cup F(P)\cup\bigcup_{\sigma=(x_0<\cdots<x_r)} P_{x_0}\star\sigma\,.
\end{equation}
Thus a mixed cell~$(u,\sigma)$ occurs exactly when~$u\le x_0$. Keep the original edge markings and use the edge markings of~$SP$ on flags. Mark~$v\to b_x$ precisely when~$v=tx$ or when~$x$ is a marked edge and~$v=sx$.

This rule is natural even for dimension-decreasing cartesian maps of atoms. Such a map~$f$ sends a flag to the ordered flag of its images with repetitions dropped. On a closed flag this is the oriented simplex operator~\cite[Proposition 9.2.14]{comb}. Each subflag of the image has a largest lift inside the given flag, consisting of all vertices mapping into it. This proves cartesianness. Joins of cartesian maps are cartesian~\cite[Proposition 1.26]{types}, and the inequality~$u\le x_0$ persists. Restriction to the indicated downsets retains the lifts below each cell. The equality~$f(tx)=t f(x)$ preserves the terminal markings. When a marked edge collapses to~$v$, its source flag degenerates and both mixed edges go to the already marked edge~$v\to b_v$.

Extend the minimally marked construction by colimits from atoms, adding the source flag and the extra mixed marking for each marked edge. This commutes with quotients by the collapse observation. As stipulated above, every cell of~$H(P)$ in dimension at least two is marked, independently of the marking of~$P$ in those dimensions. The extension recovers~\eqref{eq:H} on finite complexes since each cell occurs in the closure construction for its largest original index. The flag part is the extension by oriented simplices of the ordinary face nerve, whose nondegenerate simplices are strict flags. The original, flag and mixed types of the image of the greatest cell of a section are preserved by all transition maps. The original and flag inclusions therefore remain monic after taking colimits. We obtain natural inclusions
\begin{equation}\label{eq:Hmaps}
 \id_{\cM}\longrightarrow H\longleftarrow LS\,.
\end{equation}
The functor~$H$ preserves monomorphisms since it takes boundary generators to subcomplex inclusions and marking generators to marking extensions.

\begin{lemma}\label{lem:cellular}
To prove that both maps in~\eqref{eq:Hmaps} are objectwise weak equivalences, it suffices to check them on minimally marked atoms and on the marked edge.
\end{lemma}
\begin{proof}
All three functors preserve colimits and monomorphisms. Boundaries are built from lower-dimensional atoms. Marking a cell of dimension at least two is a weak equivalence for the identity, and~$S,H$ ignore this marking. Thus the stated checks suffice on the sources and targets of the generating cofibrations. At each cell attachment the pushout is a homotopy pushout, since all objects are cofibrant and the models are left proper. A continuous transfinite composition of cofibrations computes its homotopy colimit. Induction and retracts give the claim. The same argument works in~$\cK$ with simplex boundaries and marking generators.
\end{proof}

\begin{proposition}\label{prop:H}
Both maps in~\eqref{eq:Hmaps} are objectwise weak equivalences.
\end{proposition}
\begin{proof}
Take an atom~$A$ as in~\lref{lem:cellular}. Mark the cells above dimension one on both sources. In the case of the marked edge every edge of~$H(A)$ is marked.

\emph{Starting at the atom.} Order the flags by increasing length. For~$\sigma=(x_0<\cdots<x_r)$ put~$P=A_{x_0}$ and~$t=tx_0$. The part of~$P\star\sigma$ already present is~$P\star\partial\sigma$, since a subflag starting later has a larger first atom. Attach~$\{t\}\star\sigma$ missing~$\sigma$. A singleton adds a marked edge and its new endpoint. Otherwise this is a first outer horn with~$t\to b_{x_0}$ marked. For~$r=1$ the omitted edge~$b_{x_0}\to b_{x_1}$ and the opposite edge~$t\to b_{x_1}$ have the same marking by construction. For~$r>1$ all facets are marked.

Next attach~$P\star\sigma$ by~\lref{lem:join}. For a singleton flag on a minimally marked atom only the mixed edge from~$t$ is marked. If~$A$ is the marked edge and~$P=A$, use the edge argument with every edge marked. Both short edges of the triangle and its missing long edge are then marked.

\emph{Starting at the flags.} Order the original cells~$u$ by increasing dimension. For each~$u$, order all flags~$\rho$ strictly above~$u$, including the empty flag, by increasing length. Attach
\begin{equation*}
 A_u\star\{b_u\}\star\rho\qquad\text{with the facet } A_u\star\rho\text{ missing.}
\end{equation*}
The other faces are pure flags, have smaller original cell, or come from shorter flags. Each cell outside the flag part occurs in exactly one pair. A flag following~$u$ either starts at~$u$ or lies strictly above it, the empty flag accounting for the original cell.

For nonempty~$\rho$ the missing facet has the endpoints of the joined atom. If it is an edge, $u$ is a vertex and~$\rho$ consists of one vertex~$b_y$. The edge~$u\to b_u$ is marked and the missing edge~$u\to b_y$ has the marking of~$b_u\to b_y$. All higher cases follow from~\eqref{eq:context}.

Finally suppose~$\rho$ is empty. If~$\dim u=0$, a marked edge adds the vertex~$u$. If~$\dim u>0$, the omitted facet~$A_u$ starts at the initial vertex of the join. Its terminal context consists of the single marked edge~$tu\to b_u$, since~$tu$ has no outgoing edge in~$A_u$. When~$u$ is an edge its marking agrees with that of~$su\to b_u$. For higher~$u$ all higher contexts are marked. This completes both filtrations.
\end{proof}

\subsection{The comparison on simplices}

\begin{lemma}\label{lem:last}
The last-vertex map~$SL\to\id_{\cK}$ is a natural weak equivalence.
\end{lemma}
\begin{proof}
On~$\Delta[m]$ the map is~$I\mapsto\max I$ on nonempty subsets of~$[m]$. It commutes with all ordinal maps. An edge preserving the maximum goes to an identity, and the extra source flag of a marked edge goes to that edge. For minimal markings the section~$i\mapsto\{0,\ldots,i\}$ is a right inverse. The inclusions~$I\subseteq\{0,\ldots,\max I\}$ are marked, giving a natural equivalence after localization. For the marked interval the section preserves markings as well. Apply the simplicial argument of~\lref{lem:cellular}.
\end{proof}

\begin{proof}[Proof of \tref{thm:one}]
By~\lref{lem:L} and~\pref{prop:S}, both~$L$ and~$S$ preserve weak equivalences, since every object is cofibrant. Naturality and~\pref{prop:H} give the same property for~$H$. The comparisons of~\pref{prop:H} and~\lref{lem:last} therefore descend to inverse equivalences on the underlying $\infty$-categories. The functor induced by~$L$ is its left derived functor, proving the Quillen equivalence.
\end{proof}
\section{An obstruction to double delooping}\label{sec:double}

Fix~$2\le n<\infty$. A pointed object over~$B$ is a map to~$B$ together with a section. Its loop object is the pullback of that section along itself, with its diagonal section. We will construct a pointed map between strict $2$-categories that is a double loop object in~$\Cat_n$ and prove that its diagrammatic nerve cannot be one in~$\Dn$. Equivalences preserve these pullbacks. To use this observation against an arbitrary equivalence we must first determine where it sends our strict test objects.

\subsection{Labels in truncated objects}

Let~$\En=\tau_{\le0}\Dn$ be the ordinary category of $0$-truncated objects. For~$X\in\En$ and a marked shape~$P$ put
\begin{equation*}
 \mathcal H_X(P)=\pi_0\Map_{\Dn}(P,X)\,.
\end{equation*}
The mapping spaces are discrete up to equivalence. Hence~$\mathcal H_X$ sends homotopy pushouts to pullbacks of sets. In particular~$\mathcal H_X(A\mk)\to\mathcal H_X(A\fl)$ is injective, since~$A\mk\amalg_{A\fl}A\mk=A\mk$. We call its image the marked labels. A label on a finite complex consists of compatible atom labels respecting the markings. A marked horn has a unique filler in these sets.

\begin{lemma}\label{lem:detect}
Bijections on all~$A\fl$ and~$A\mk$ labels detect isomorphisms in~$\En$. A monomorphism in~$\En$ induces injections on all labels.
\end{lemma}
\begin{proof}
Boundary inclusions and top marking maps form a cellular model~\cite[Lemma 3.20]{models}. Their domains and codomains are finite gluings of the indicated shapes. At a successor stage the pushout along a cofibration computes a homotopy pushout, even if the attaching map is not injective. This follows by factoring the attaching map as a cofibration followed by a weak equivalence and using left properness. At a limit stage a continuous sequence of cofibrations computes its homotopy colimit. Mapping into truncated targets converts all these colimits into limits of sets. Every object is a retract of a cellular object, so the bijections extend to every input and Yoneda applies. For the second assertion~$\En$ is closed under pullbacks. The diagonal of a monomorphism there is invertible in~$\Dn$, and mapping into this diagonal gives the injections.
\end{proof}

A strict category is \emph{gaunt} if all strictly invertible positive-dimensional cells are identities. From here through~\pref{prop:rigidity}, let~$D$ range over gaunt strict $2$-categories, extended by identities in higher dimensions. By~\cite[Definitions 2.13, 2.24, Lemma 2.27 and Theorem 2.66]{stricter} these are stricter $\omega$-categories. Here one applies the strict comparison in dimension two, then uses the definition of a stricter $2$-category as a stricter $\omega$-category with only identities above dimension two. In particular compatible strict functors on closed atoms of any complex~$P$ extend uniquely to~$\Mol/P$. This invokes the dimension bound in that theorem only for the target~$D$, even when~$n$ is large. Write
\begin{equation*}
 \Nd D(A)=\Hom_{\mathrm{strict}}(\Mol/A,D)
\end{equation*}
for the diagrammatic nerve~\cite[\S 4.18]{stricter}, marking the labels with identity top value. Degenerate labels have that property.

\begin{lemma}\label{lem:strict}
The marked nerve~$\Nd D$ is fibrant and $0$-truncated in~$\Dn$. For every marked diagrammatic set~$P$, ordinary maps~$P\to\Nd D$ compute morphisms in the homotopy category.
\end{lemma}
\begin{proof}
For~$r=0$ one simply chooses an object of~$D$. For~$r>0$, extensions of a labelled boundary of an $r$-atom~$A$ are in bijection with $r$-cells between the values of the two sides in~$D$. Indeed apply the pushout of~\cite[Corollary 2.34]{stricter} to the subdivision~$O_r\rightsquigarrow A$, using~\cite[Corollaries 2.22--2.23 and \S 2.40]{stricter} on the boundary.

In a marked horn~\eqref{eq:context} let~$b$ be the value of the opposite side. Each~$L_i,R_i$ evaluates to a unit as an $i$-cell. The contexts for~$i<k$ act by units on both $(k-1)$-boundaries of the unknown. At~$i=k$ the source and target of~$L_k$ agree with the source of the inner expression, and dually for~$R_k$. Hence the prescribed faces of~$x$ are those of~$b$. Assign~$b$ to~$x$ and~$\id_b$ to the top. When~$x$ must be marked, $b$ is an identity. For~$k=0$ repeat the given vertex. The marked top forces precisely these values, so the filler is unique.

The marked witnesses of an inverse extension give strict left and right inverse equations after evaluation~\cite[proof of Lemma 4.10]{models}. Gauntness forces the newly marked cells to be identities. The triviality extensions lift since~$n\ge2$. This proves fibrancy by~\cite[Lemma 4.8]{models}.

For the diagonal, each map of the generating set~$\operatorname{an}(J_{\mathrm{ind}})$ is a marked horn or a map with underlying identity. This follows from the endpoint and two-endpoint products in~\cite[\S 1.8, Lemmas 4.5--4.7 and proof of Lemma 4.8]{models}. Restriction into~$\Nd D$ is injective on ordinary maps for both types. Thus the diagonal lifts against the full set. Since its target is fibrant it is a fibration by~\cite[Theorem 1.14]{models}. Its strict pullback along itself computes the homotopy pullback and equals~$\Nd D$. The diagonal is therefore a monomorphism in~$\Dn$, proving $0$-truncation. The object itself serves as a path object, so homotopic maps to it agree.
\end{proof}

\subsection{Recognizing the two-dimensional tests}

The intrinsic recognition of globes goes back to rigidity results for higher categories~\cite[\S 4]{bsp}, \cite[\S\S 4.3--4.4]{agg}. We need a comparison between two different categories of truncated objects. We will recognize just enough of the diagrammatic side to recover the strict $2$-categories and functors used in the obstruction.

A label on a general atom records an entire boundary as well as a top cell. We first separate these data by replacing the boundary, one dimension at a time, by a globular one. For a $d$-atom~$A$ with~$d>0$ start with~$R_0=A$. For~$1\le i<d$ adjoin fresh $i$-globes~$B_i^\pm$ parallel to the indicated boundaries and form
\begin{align}\label{eq:frame}
 L_{i+1}&=(B_i^-\Rightarrow\partial_i^-R_{i-1}),\qquad
 Q_{i+1}=(\partial_i^+R_{i-1}\Rightarrow B_i^+)\,,\notag\\
 R_i&=L_{i+1}\gl i R_{i-1}\gl i Q_{i+1}\,.
\end{align}
The lower boundaries are already globular, so the sides of each new atom are round. The new $i$-boundaries are~$B_i^-,B_i^+$. In particular~$R_{d-1}$ is round. Adjoin a parallel $d$-globe~$G$ and an atom~$R_{d-1}\Rightarrow G$. Mark the top cells of the caps~$L_{i+1},Q_{i+1}$ and of this last atom.

Delete the three top cells of~$A,G$ and the last atom to obtain the \emph{frame}. It contains~$\partial A$ and~$\partial G$. With either~$A$ or~$G$ restored it is a marked horn by~\eqref{eq:context}. One may instead mark both distinguished top cells, since all other $d$-cells are marked caps. A boundary label on~$\partial A$ extends to the frame by filling each cap in turn with its new globe missing. At step~$i$ the opposite side still contains the original~$\partial_i^\pm A$, by the boundary rule for lower pastings. We may leave those original $i$-faces unmarked even when their labels are marked.

\begin{lemma}\label{lem:frame}
Let~$m\colon X\hookrightarrow\Nd D$ be a subobject in~$\En$. An atom label of top value~$u$ lifts through~$m$ exactly when its boundary and the globular label of~$u$ lift. For a prescribed top marking use the marked globular label.
\end{lemma}
\begin{proof}
The point case is immediate. Otherwise extend the lifted boundary to the frame in~$\mathcal H_X$. In~$\Nd D$ the caps have identity top values, so they change neither the central value~$u$ nor its globular faces. From a lift of the original label, the horn missing~$G$ gives the globular lift by uniqueness in~\lref{lem:strict}. Conversely a lifted globular label fits this frame since the boundaries agree downstairs and~$m$ is injective on labels. The horn missing~$A$ gives the required lift. For a marked label prescribe both top markings in this last step.
\end{proof}

Write~$\eta_k\colon (O_k)\fl\to\Nd G_k$ for the universal globular label. Let~$\partial G_k$ here mean the strict subcategory generated by its two faces, empty for~$k=0$.

\begin{lemma}\label{lem:greatest}
For~$0\le k\le2$, $\Nd(\partial G_k)$ is the greatest proper subobject of~$\Nd G_k$ in~$\En$. Precomposition with~$\eta_k$ gives an injection
\begin{equation*}
 \Hom_{\En}(\Nd G_k,X)\longrightarrow \mathcal H_X((O_k)\fl)
\end{equation*}
for every~$X\in\En$. For~$X=\Nd D$ this is a bijection onto the set~$D_k$ of $k$-cells.
\end{lemma}
\begin{proof}
The boundary inclusion is monic by~\lref{lem:strict} and omits~$\eta_k$. A subobject admitting~$\eta_k$ admits all its lower generating globular faces. It also admits every iterated identity on these generators and on the top, with its marked version. Indeed the inclusion of one side of a globe marked only at the top is a marked horn, and its extension downstairs is the identity. This accounts for every cell of the strict globe. Induction on atom dimension using~\lref{lem:frame} now supplies every label, so~\lref{lem:detect} gives the whole object.

Otherwise represent the subobject by an ordinary map from a fibrant model of its source. If the top value of any closed atom is the universal generator or an iterated identity on it, apply~\lref{lem:frame} and take faces to lift~$\eta_k$, a contradiction. Hence all closed atom values belong to the boundary. By induction over faces and the description of extensions in~\lref{lem:strict}, all labels factor through the boundary nerve, including their markings.

Two morphisms agreeing on~$\eta_k$ have an equalizer containing~$\eta_k$, since the equalizer is computed in~$\Dn$ and the mapping spaces into truncated targets are discrete up to equivalence. It is therefore the entire object. Finally each~$k$-cell of~$D$ defines a strict functor~$G_k\to D$, giving surjectivity in the stated case.
\end{proof}

\begin{proposition}\label{prop:rigidity}
Suppose~$E\colon\En\to\Gaunt_n$ is an equivalence of ordinary categories. After a fixed choice of dimensionwise opposites, there are natural isomorphisms~$D\cong E(\Nd D)$ for all gaunt strict $2$-categories and strict functors between them.
\end{proposition}
\begin{proof}
Put~$T(D)=E(\Nd D)$. Subobjects in~$\Gaunt_n$ are strict subcategories. Indeed the globes detect cellwise injectivity, and strict subcategories inherit gauntness.

\emph{Globes.} The nerve of~$G_0$ is terminal, identifying~$T(G_0)$ with~$G_0$. Suppose the identification has been made through~$k-1$ together with the face maps, for~$k=1$ or~$2$. By~\lref{lem:greatest} the natural bijections
\begin{equation*}
 D_j\cong\Hom_{\En}(\Nd G_j,\Nd D)\cong\Hom_{\Gaunt_n}(T(G_j),T(D))\cong T(D)_j\qquad(j<k)
\end{equation*}
respect faces. Indeed the first bijection sends a cell to the nerve of its classifying functor, so precomposition with a face selects the corresponding face. Identities are preserved by uniqueness of the common retraction of the two face maps. Thus~$A=T(G_k)$ has the usual globular boundary in dimensions below~$k$, contained in its greatest proper subcategory~$B_0=T(\partial G_k)$.

The two principal faces jointly generate~$\Nd(\partial G_k)$ as a subobject. Any subobject admitting both admits all globular labels and their marked identities, hence all labels by~\lref{lem:frame}. This property is invariant under equivalence. In~$A$ the two faces generate exactly the strict globular boundary, as there are no further nonunit composites between them. Hence~$B_0=\partial G_k$.

Choose a cell of least dimension~$d$ outside~$B_0$. Its generated subcategory must be all of~$A$. If~$d>k$, its parallel $(d-1)$-faces in~$B_0$ would be identities and hence equal. They could supply at most one of the two principal $(k-1)$-faces. For~$d=k$ both distinct principal faces are likewise needed, since taking identities of lower cells cannot supply a missing generator. Thus the cell goes between those two faces. The classifying functor from~$G_k$ is injective, and its image generates~$A$ and is already closed under composition. This identifies~$T(G_k)$ with~$G_k$, reversing dimension~$k$ if needed without changing earlier identifications.

\emph{Higher cells.} We now have the desired natural globular bijections through dimension two. The maps~$\Nd G_j\to\Nd D$ for~$j\le2$ jointly generate~$\Nd D$ as a subobject. Indeed a subobject admitting all of them has every globular label through dimension two. Higher labels on globes are iterated identities, supplied with their markings by the same horn argument. Apply~\lref{lem:frame} inductively and then~\lref{lem:detect}. Transport this property to~$T(D)$. Every map in the transported family factors through its strict $2$-skeleton, consisting of the cells through dimension two and their iterated identities. This subcategory must consequently be all of~$T(D)$. This argument uses joint generation by the maps from the three globes. Knowing the sets of cells through dimension two alone would leave open the possibility of additional higher cells.

\emph{Composition.} Proceed by increasing~$j=1,2$. For~$i<j$ take the free composable pair~$P=G_j\amalg_{G_i}G_j$ glued from output to input. It is gaunt, and parallel $j$-cells in~$P$ coincide. For~$(j,i)=(1,0),(2,1)$ these are~$[2]$ and its suspension. For~$(2,0)$ the consecutive hom categories are~$[1],[1]$, the long hom is~$[1]\times[1]$ and composition is pairing. The same uniqueness holds in~$T(P)$ by the globular bijections. The image of the universal composite and the composite of the images have the same faces by induction and the globular axioms, so they agree. Naturality for~$P\to D$ gives the result for every pair.
\end{proof}
\subsection{A double loop object in the standard theory}\label{sub:weights}

We need two distinct ways of continuing a $2$-cell that become equal after a fixed prefix. Let~$\Gamma$ be a nonzero abelian group. We will arrange that one continuation acts on~$\Gamma$ by zero and the other by the identity. Taking~$\Gamma=\Z$ gives integer weights, while~$\Gamma=\mathbb F_2$ gives a finite test. Let~$B$ have objects~$0,1,2$ and generating arrows
\begin{equation*}
 e,f\colon0\to2,\qquad a,p,c\colon0\to1,\qquad b,q,d\colon1\to2\,.
\end{equation*}
Throughout the presentation products are read from left to right, including vertical strings. A pair of tracks in parentheses denotes horizontal composition, with an arrow standing for its identity $2$-cell. For~$i,j\in\{0,1\}$ take the generators
\begin{equation}\label{eq:alphabet}
\begin{gathered}
 P\colon e\Rightarrow ab,\qquad Q\colon a\Rightarrow c,\qquad
 R\colon b\Rightarrow d,\qquad S\colon cd\Rightarrow f,\\
 K\colon e\Rightarrow pq,\quad L\colon pq\Rightarrow f,\quad
 X_i\colon a\Rightarrow p,\quad Y\colon p\Rightarrow c,\quad
 Z\colon b\Rightarrow q,\quad H_j\colon q\Rightarrow d
\end{gathered}
\end{equation}
and impose exactly the relations
\begin{equation}\label{eq:relations}
 Q=X_iY,\qquad R=ZH_j,\qquad P(X_i Z)=K,\qquad(YH_j)S=L\,.
\end{equation}
For~$\beta=P(QZ)\colon e\Rightarrow cq$ the interchange law gives
\begin{equation}\label{eq:beta}
 \beta=K(Yq),\qquad (YR)S=(pZ)L,\qquad
 \beta(cH_j)S=KL=P(QR)S\,.
\end{equation}
For instance, expand~$Q=X_iY$, perform~$Z$ alongside~$X_i$, and use the third relation to get the first equality. Although the two suffixes~$(cH_j)S$ give the same answer after~$\beta$, they will act differently on a lift of~$\beta$.

Assign to a $2$-arrow~$\gamma\colon u\Rightarrow v$ the group
\begin{equation*}
 A_\gamma=\begin{cases}
 \Gamma & u=e,\ v\in\{cq,cd,f\},\\
 0 & \text{otherwise}.
 \end{cases}
\end{equation*}
The category~$\BG$ has the objects and arrows of~$B$. Its $2$-arrows above~$\gamma$ are indexed by weights in~$A_\gamma$. A factor is called weighted when its group is nonzero, even at weight zero. Give a composite with no weighted factor weight zero. Transport a weight through a vertical suffix by the following multipliers.
\begin{equation}\label{eq:mult}
\begin{array}{c|cccc}
 \text{suffix} &\id& cH_j &(cH_j)S&S\\ \hline
 \text{multiplier}&1&j&j&1
\end{array}
\end{equation}
Horizontal composition preserves the weight of a weighted factor. The projection~$\rho\colon\BG\to B$ has the zero section~$\sigma_0$.

The coefficient system here is a concrete instance in dimension two of the local systems of~\cite[Definitions 3.5.10--3.5.11]{cobordism} and~\cite[Definition 5.14 and Remark 5.15]{hnp}. We give the construction on nerves to check its compatibility with the section and with the ambient dimension~$n$.

\begin{lemma}\label{lem:deloop}
These rules define gaunt strict $2$-categories. For every finite~$n\ge2$ the pointed map~$(\rho,\sigma_0)$ is a double loop object in~$(\Cat_n)_{/B}$.
\end{lemma}
\begin{proof}
Give the tracks~$a,p,c$ and~$b,q,d$ heights~$0,1,2$ in the indicated orders, add heights on pairs and give~$e,f$ heights~$-1,5$. Every nonidentity rewrite increases height. The object graph is directed and there are no weights over identities. This excludes nontrivial invertible cells.

No nonidentity $2$-step enters~$e$. Thus a vertical string has at most one weighted factor, preceded only by units. Its possible suffixes are precisely those of~\eqref{eq:mult}. In particular from~$cq$ the only move is via~$cH_j$ to~$cd$, from which only~$S$ is available. Neither side of any relation in~\eqref{eq:relations} occurs in these words, even in context. The relation involving~$ZH_j$ requires a preceding~$Z$, and that involving~$(YH_j)S$ requires~$Y$. The two suffixes remain distinct. The only nontrivial splitting of a suffix goes through~$cd$, and its two multipliers multiply to the prescribed one. This proves vertical associativity, also when a subcomposite acquires a nonzero weight group with weight zero. A weighted factor spans~$0$ to~$2$, so a horizontal neighbour is necessarily a unit. In an interchange square with such a factor the adjacent column consists of units. Without a weighted factor both composites have weight zero. This proves interchange and the remaining composition laws.

Replace each weight group by the simplicial abelian group~$K(A_\gamma,2)$, using the same zero and identity maps. Take the Dold--Kan model associated to the complex concentrated in degree two. The preceding verification works degreewise, giving a simplicial strict $2$-category with fixed objects and arrows. Extend by identities and take its degreewise $\Theta_n$-nerve, obtaining a simplicial presheaf~$Y$ over the discrete nerve of~$B$. Its values on~$G_0,G_1$ are discrete, and
\begin{equation*}
 Y(G_2)=\coprod_{\gamma\in B_2} K(A_\gamma,2),\qquad
 Y(G_i)=Y(G_2)\quad(2<i\le n)\,.
\end{equation*}
In a globular sum add one globe at a time. The restriction from the new globe to the common globe is a Kan fibration, since it either has discrete target or is the identity on~$Y(G_2)$. The strict pullbacks expressing the nerve on sums are therefore homotopy pullbacks. For the completeness test take an injectively fibrant replacement~$Y\to Y'$ of the underlying simplicial presheaf. This objectwise weak equivalence preserves the homotopy pullback conditions. In dimensions one and two the components of the cells with fixed lower boundaries are computed using~$Y$, since the lower data are discrete. Each~$K(A_\gamma,2)$ is connected, so the compositions on components in these dimensions are those of~$B$. The height argument excludes all equivalences except identities, and the fibre over each identity is a point. Thus the identity operation is an equivalence onto the union of equivalence components in those dimensions. For~$3\le i\le n$ the identity operation
\begin{equation*}
 Y'(G_{i-1})\longrightarrow Y'(G_i)
\end{equation*}
is a weak equivalence by comparison with the isomorphism for~$Y$. In particular each component contains an identity. This verifies completeness in every dimension by~\cite[\S 11.14 and Corollary 11.17]{rezk}.

Point~$Y$ by zero. For a fixed labelling~$b\colon\theta\to B$ let~$V_{\theta,b}$ be the set of its lifts to~$\BG$. It is an abelian group under coordinatewise addition. Indeed the equations for compatible weights use only zero maps, projections and equalities, and restriction along every $\Theta_n$-operator is a homomorphism. In particular the group of lifts is a finite limit of the weight groups. The Dold--Kan functor~$K(-,2)$ preserves these ordinary finite limits in simplicial abelian groups, being a finite power in each degree. Thus, naturally in the labelling,
\begin{equation*}
 Y(\theta)_b\cong K(V_{\theta,b},2),\qquad
 \pi_0\Omega^2_0 Y(\theta)_b\cong V_{\theta,b}\,.
\end{equation*}
Limits of complete $\Theta_n$-spaces are computed objectwise. Each double loop space displayed here has contractible components, so passage to components is an equivalence. These equivalences respect restriction and carry the constant double loops to the zero lifts. Thus the relative double loop object is the strict nerve of~$(\rho,\sigma_0)$ as a pointed object over~$B$.
\end{proof}

Now suppose~$F\colon\Dn\simeq\Cat_n$. It induces an equivalence of the full subcategories of $0$-truncated objects. On the standard side the strict nerve identifies~$\Gaunt_n$ with~$\tau_{\le0}\Cat_n$. Indeed, evaluation is represented by the reflected representables, so a truncated object of this degree has discrete values up to equivalence. Conversely an objectwise $0$-truncated presheaf is $0$-truncated in the presheaf category and hence also in any full subcategory containing it. The characterization of discrete complete Segal $\Theta_n$-spaces is precisely~\cite[Corollary 12.3]{bsp}. The dimensionwise opposites in~\pref{prop:rigidity} extend to autoequivalences of~$\Cat_n$ by reversing the corresponding ordinal directions of~$\Theta_n$. This permutes the globular Segal diagrams and preserves completeness. After composing~$F$ with these opposites, \pref{prop:rigidity} identifies~$F\Nd B$ with~$B$ and~$F\Nd\BG$ with~$\BG$. Naturality identifies the projection and the zero section simultaneously. Since the mapping spaces between the truncated objects are discrete up to equivalence, these identifications give an equivalence of the pointed diagrams, including the section equation.

The resulting equivalence of slices over~$\Nd B$ and~$B$ preserves the terminal object and pullbacks. Hence it preserves loop objects with their diagonal sections. Transporting the pointed~$Y$ back would give a pointed object~$X$ over~$\Nd B$ with an equivalence in the pointed slice
\begin{equation}\label{eq:hyp}
 \Omega^2_{\Nd B}X\simeq(\Nd\BG\xrightarrow{\Nd\rho}\Nd B,\Nd\sigma_0)\,.
\end{equation}
We will contradict~\eqref{eq:hyp}. The marked horns used below are available in every dimension for each finite~$n$. Only the threshold for the triviality extensions varies with~$n$~\cite[\S 3.24]{models}. We specify markings on the sources of the tests. We make no assumption that cells of~$X$ above dimension two are marked.
\subsection{A cut formula for relative mapping spaces}\label{sub:cut}

A class supported on one cell may become trivial when we compose a diagram. We will test this by cutting the diagram immediately after that cell. The cut lowers the dimension by one and replaces a connecting class by the class from which it came. Since we will cut the same diagram in two ways, we must compare the resulting tests with one fixed composition map.

We work in~$\cV=(\Dn)_{/\Nd B}$, with~$B$ as above. The cut argument works over any gaunt strict $2$-category. On each labelled shape we mark all cells of dimension at least three and leave lower nondegenerate cells unmarked. These markings are compatible with the labelling since all higher cells of~$B$ are identities. Let~$X$ be any pointed object of~$\cV$. Its section supplies compatible base points, denoted by~$0$, on the spaces
\begin{equation*}
 M(K)=\Map_{\cV}(K,X)\,,\qquad
 M(K,L)=\fib_0\bigl(M(K)\longrightarrow M(L)\bigr)
\end{equation*}
for labelled inclusions~$L\subseteq K$. Write~$M[K]=M(K,\partial K)$ for a pure molecule~$K$. We take all mapping spaces and fibres in the derived sense. The section~$1_{\cV}\to X$ makes~$M(-)$ a contravariant functor to pointed spaces. Thus~$M(K,L)$ is a functor of the arrow~$L\to K$, with values in pointed spaces, obtained by taking a limit. In particular all the restriction diagrams below are obtained from diagrams of arrows or triples in~$\cV$. We invert objectwise equivalences of diagrams in their functor $\infty$-categories. This keeps the inverses compatible with changes of relative conditions and with the base points.

For~$I\subseteq L\subseteq K$, pasting the pullback squares defining the fibres gives a natural fibre sequence
\begin{equation}\label{eq:fibre}
 M(K,L)\longrightarrow M(K,I)\longrightarrow M(L,I)\,.
\end{equation}
We use its connecting \emph{map of pointed spaces} $\Omega M(L,I)\to M(K,L)$. Indeed, for a pointed map~$E\to F$ the connecting map is induced by~$*\to E$ on the pullbacks~$*\times_F *\to E\times_F *$. This description gives naturality in triples, and the connecting map is an equivalence whenever~$E$ is contractible. In particular its map on components is then a bijection of pointed sets.

If~$K=U\cup V$ is a union of closed subcomplexes, restriction gives
\begin{equation*}
 M(K,V)\xrightarrow{\ \simeq\ } M(U,U\cap V)\,.
\end{equation*}
In fact the union is a homotopy pushout in the marked model, hence also in the slice, and taking the fibre over the section gives this equivalence. We refer to its inverse as extension by zero. Excision here concerns the labelled shapes themselves.

For a round $d$-molecule~$P$ with~$d\geq 2$, let~$w$ be a single $d$-atom with the same oriented boundary and a fresh top cell labelled by the composite of~$P$. We call~$w$ the merger of~$P$. Choose a cap~$W$ of type~$P\Rightarrow w$ or~$w\Rightarrow P$. The top label is an identity. In either orientation~$P\hookrightarrow W$ is a marked horn omitting the top cell of~$w$. Indeed the omitted side is a single atom, and the $d$-cells on both sides are all unmarked if~$d=2$ and all marked if~$d>2$. Thus
\begin{equation*}
 w\longrightarrow W\xleftarrow{\ \simeq\ }P
\end{equation*}
defines a morphism~$\mu_P\colon w\to P$ in~$\cV_{\partial P/}$. Taking the inverse in this undercategory keeps the boundary fixed. For a $d$-cell~$y$ of~$P$ define
\begin{equation}\label{eq:by}
 b_{P,y}\colon M[\cl y]\xrightarrow{\ \simeq\ }
 M(P,P\setminus\{y\})\longrightarrow M[P]\xrightarrow{\mu_P^*}M[w]\,,
\end{equation}
where the first map is extension by zero. All inverses of equivalences in this construction are taken in the indicated $\infty$-categories.

For a $d$-atom~$Y=\cl y$ and a facet~$x$ of~$Y$, use the triple~$Y\setminus\{y,x\}\subseteq\partial Y\subseteq Y$. Excision at~$x$ gives a connecting map~$\lambda_{y,x}\colon\Omega M[\cl x]\to M[Y]$. For~$r\geq 1$ write
\begin{equation}\label{eq:delta}
 \delta_{y,x}=\pi_{r-1}\lambda_{y,x}\colon
 \pi_r M[\cl x]\longrightarrow\pi_{r-1}M[Y]\,.
\end{equation}
There is no horn condition on the deletion of~$y$ and~$x$.

\begin{lemma}[Cut at a round intermediate slice]\label{lem:cut}
Let~$d\geq3$ and~$q=d-1$. Let~$P=P_-\gl{q}P_+$ be a pasting of round $d$-molecules with successive $q$-slices~$s,T,t$. Assume that~$P$ and~$T$ are round, that~$s,t$ are single atoms, and that any two of~$s,T,t$ meet precisely in their common boundary. Let~$y$ be a $d$-cell of~$P_-$ with an output facet~$x$ that is a top cell of~$T$ and has no other coface in~$P_-$.

Fix either orientation for the cap on~$P$. Use the cap~$k\Rightarrow T$ for~$T$, where~$k$ is its merger. There is a pointed equivalence~$\Phi\colon\Omega M[k]\to M[w]$ and a pointed homotopy
\begin{equation}\label{eq:strongcut}
 b_{P,y}\lambda_{y,x}\simeq\Phi\,\Omega b_{T,x}\,.
\end{equation}
Consequently, for every~$r\geq1$ and~$a\in\pi_r M[\cl x]$,
\begin{equation}\label{eq:criterion}
 (b_{P,y})_*\,\delta_{y,x}(a)=0
 \quad\Longleftrightarrow\quad
 (b_{T,x})_*a=0\,.
\end{equation}
\end{lemma}

\begin{proof}
Put~$D=\partial T$ and~$H=s\cup t=\partial P$. The equivalence~$\Phi$ may depend on the cut. The left side of~\eqref{eq:strongcut} uses only the fixed cap and the chosen incident cells. We first compare the direct cap with one adapted to the cut. We then apply naturality of the connecting map and restore the outer boundary.

\smallskip
\noindent\emph{Comparing the caps.}
Denote atoms by their closures and take fresh interiors throughout. Form
\begin{equation*}
 c\colon k\Rightarrow T\,,\qquad u\colon s\Rightarrow k\,,\qquad
 v\colon k\Rightarrow t\,,\qquad Z=u\gl{q}v\,.
\end{equation*}
For~$W\colon P\Rightarrow w$ introduce
\begin{equation}\label{eq:moves}
 A_-\colon P_-\Rightarrow u\gl{q}c\,,\qquad
 A_+\colon c\gl{q}P_+\Rightarrow v\,,\qquad
 C\colon Z\Rightarrow w\,.
\end{equation}
For~$W\colon w\Rightarrow P$ reverse the three arrows in~\eqref{eq:moves}, keeping~$c,u,v$ as given. The $d$-molecules~$u\gl{q}c$, $c\gl{q}P_+$ and~$Z$ have pairs of ends~$(s,T)$, $(k,t)$ and~$(s,t)$, respectively. In each pair the intersection is~$D$, and the lower boundaries are those of the round slices. This gives roundness. The two sides of each comparison meet precisely in their outside boundary, since~$k\cap P=D$ and the new top cells are fresh. The labels extend by identities in~$B$. In particular when~$d=3$, the $2$-values of~$s,T,t$ coincide by the labellings of~$P_-,P_+$, and~$k$ has that same value.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.93cm,y=.94cm,>=stealth,
  every node/.style={font=\small,inner sep=1.6pt},
  level/.style={->,line width=.54pt},
  move/.style={->,line width=.75pt},
  fixed/.style={line width=.85pt}]
 \begin{scope}[shift={(1.85,-1.98)}]
   \fill[black!6] (0,1.76) .. controls (-2.4,1.1) and (-2.4,-1.1) ..
           (0,-1.76) -- cycle;
   \draw[fixed] (0,1.76) .. controls (-2.4,1.1) and (-2.4,-1.1) ..
           (0,-1.76) .. controls (2.4,-1.1) and (2.4,1.1) .. cycle;
   \draw[densely dashed] (0,1.76) -- (0,-1.76);
   \draw[fill=black!16,line join=round] (0,.37) -- (-.57,.62) --
      (-1.07,.18) -- (-.82,-.45) -- (0,-.36) -- cycle;
   \draw[line width=1.65pt] (0,.37) -- (0,-.36);
   \fill (0,1.76) circle (1.25pt) (0,-1.76) circle (1.25pt);
   \node[above] at (0,1.76) {$D$};
   \node[below] at (0,-1.76) {$D$};
   \node[left] at (-1.8,0) {$s$};
   \node[right] at (1.8,0) {$t$};
   \node[right] at (0,1.24) {$T$};
   \node at (-.74,.94) {$P_-$};
   \node at (.89,.94) {$P_+$};
   \node at (-.53,.08) {$y$};
   \node[right] at (.04,0) {$x$};
 \end{scope}
 \begin{scope}[shift={(5.05,0)}]
   \foreach \i in {0,1,2,3}{
     \node (s\i) at (0,{-1.32*\i}) {$s$};
     \node (t\i) at (7.25,{-1.32*\i}) {$t$};
   }
   \node (T0) at (4.54,0) {$T$};
   \node (k1) at (2.6,-1.32) {$k$};
   \node (T1) at (4.54,-1.32) {$T$};
   \node (k2) at (2.6,-2.64) {$k$};
   \draw[level] (s0) -- node[above] {$P_-$} (T0);
   \draw[level] (T0) -- node[above] {$P_+$} (t0);
   \draw[level] (s1) -- node[above] {$u$} (k1);
   \draw[level] (k1) -- node[above] {$c$} (T1);
   \draw[level] (T1) -- node[above] {$P_+$} (t1);
   \draw[level] (s2) -- node[above] {$u$} (k2);
   \draw[level] (k2) -- node[above] {$v$} (t2);
   \draw[level] (s3) -- node[above] {$w$} (t3);
   \draw[move] (1.93,-.15) -- node[right] {$A_-$} (1.93,-1.12);
   \draw[move] (4.24,-1.47) -- node[right] {$A_+$} (4.24,-2.42);
   \draw[move] (3.02,-2.79) -- node[left] {$C$} (3.02,-3.74);
   \draw[thin,dotted] (7.55,0) -- (8.25,0) (7.55,-3.96) -- (8.25,-3.96);
   \draw[move,dashed] (7.95,-.04) -- node[right] {$W$} (7.95,-3.92);
 \end{scope}
\end{tikzpicture}
\caption{A cut and its cap comparison (schematic). On the left the two dots
together represent~$D=\partial T$. The heavy segment is the output facet~$x$ of~$y$.
On the right the horizontal arrows are $d$-dimensional pastings. The three solid vertical arrows, with the unchanged factors, paste to a
$(d+1)$-molecule~$R$ parallel to the dashed cap~$W\colon P\Rightarrow w$.
For the opposite cap reverse all four vertical arrows, keeping
$c\colon k\Rightarrow T$ and the other horizontal arrows fixed.}
\label{fig:cut}
\end{figure}

We build the comparison in Figure~\ref{fig:cut} by successive horn attachments. Starting with~$P$, attach~$c$ missing~$k$, then~$A_-$ missing~$u$, then~$A_+$ missing~$v$. Call the result~$J$. Attach~$C$ missing~$w$ to obtain~$R=J\cup C$. Each step is a pushout of a marked horn in either orientation. At the first step the $q$-cells on both sides are unmarked for~$q=2$ and marked for~$q>2$. At the other steps the omitted $d$-cell and the opposite $d$-cells are marked. The only nontrivial context of an omitted cell is the marked $d$-atom~$c$ following~$u$ in~$A_-$. In particular both inclusions~$P\to J\to R$ are equivalences.

For the first orientation the union~$R$ admits the decomposition
\begin{equation*}
 R=(A_-\gl{q}P_+)\gl{d}
   (u\gl{q}A_+)\gl{d} C\,.
\end{equation*}
Indeed~$A_-\cap P_+=T$ and~$u\cap A_+=k$. The two parenthesized factors meet in~$u\cup c\cup P_+$, their matching $d$-boundary, since~$P_-\cap P_+=T\subseteq c$. Their union is~$J$, which meets~$C$ in~$Z$. For the reverse orientation we have
\begin{equation*}
 R=\bigl(C\gl{d}(u\gl{q}A_+)\bigr)\gl{d}(A_-\gl{q}P_+)\,.
\end{equation*}
The successive $d$-boundaries in this order are~$w$, $Z$, $u\gl q c\gl q P_+$ and~$P$. Indeed~$C\cap(u\cup A_+)=Z$ and~$C\cap(A_-\cup P_+)=u\cup t\subseteq u\cup c\cup P_+$, so this order introduces no further intersection. The outside $d$-boundaries of~$R$ are~$P,w$ in the prescribed order. They meet in~$H$, and all lower boundary intersections agree with those of~$P$. Hence~$R$ is round.

We have~$R\cap W=P\cup w$. Form the $(d+2)$-atom~$F=(R\Rightarrow W)$, labelled by an identity. The inclusion~$R\to F$ is a marked horn omitting the single marked facet~$W$. All the $(d+1)$-cells of~$R$ are marked, and the omitted side is a single atom. The inclusion~$W\to F$ is also an equivalence by two-out-of-three on~$P\to W\to F$. Consequently the two diagrams
\begin{equation*}
 w\longrightarrow W\xleftarrow{\ \simeq\ }P\,,\qquad
 w\longrightarrow R\xleftarrow{\ \simeq\ }P
\end{equation*}
map to the same diagram through~$F$ by equivalences fixing~$w$ and~$P$ in~$\cV_{H/}$. Write~$i\colon P\to J$ and~$j\colon Z\to J$ for the inclusions. Since~$Z\to C\to R$ and~$Z\to J\to R$ coincide, the second diagram represents~$i^{-1}j\mu_Z$, with~$\mu_Z$ defined by~$C$. We have proved~$\mu_P\simeq i^{-1}j\mu_Z$ under~$H$. To see explicitly that this comparison is pointed, let~$1_{\cV}$ be the terminal object of the slice. We have
\begin{equation*}
 M(K,H)\simeq\Map_{\cV_{H/}}\bigl((H\to K),(H\to1_{\cV}\to X)\bigr)\,.
\end{equation*}
Factoring through~$(H\to1_{\cV})$ gives a base point natural in~$K$. Thus the comparison under~$H$ induces a pointed homotopy on relative mapping spaces.

\smallskip
\noindent\emph{The connecting map at the cut.}
Put~$L=P_-\setminus\{y\}$ and~$I=L\setminus\{x\}$. These are closed by the coface assumption, with~$T\subseteq L$, $T\setminus\{x\}\subseteq I$ and~$s\subseteq I$. Listing the largest term of each triple first, we have inclusions
\begin{equation}\label{eq:triples}
 (P_-,L,I)\longrightarrow (A_-,L\cup c,I)
             \longleftarrow (u,s\cup k,s)\,.
\end{equation}
The left arrow is an objectwise equivalence. Its first term attaches~$c$ and~$A_-$ by the first two horns above, its second attaches~$c$ by the first horn, and its third is the identity. Invert the corresponding restrictions and then restrict along the right arrow. Applying~\eqref{eq:fibre} gives a map of fibre sequences
\begin{equation*}
\begin{tikzcd}[column sep=large]
 {M(P_-,L)} \arrow[r]\arrow[d,"f"'] & {M(P_-,I)}\arrow[r]\arrow[d]& {M(L,I)}\arrow[d,"g"]\\
 {M[u]} \arrow[r]& {M(u,s)}\arrow[r]&{M(s\cup k,s)}
\end{tikzcd}
\end{equation*}
Put~$Y=\cl y$. We have~$Y\cap L=\partial Y$, $Y\cap I=Y\setminus\{y,x\}$, $P_-=I\cup Y$ and~$L=I\cup\partial Y$. Thus restriction from the top triple to~$(Y,\partial Y,Y\setminus\{y,x\})$ is an excision equivalence on all three terms of the fibre sequence. With the identification $M(L,I)\simeq M[\cl x]$, its connecting map is~$\lambda_{y,x}$. The bottom connecting map~$\lambda_u\colon\Omega M[k]\to M[u]$ is an equivalence. Indeed~$M(s\cup k,s)\simeq M[k]$ by excision and~$M(u,s)$ is contractible by the marked horn~$s\to u$ omitting~$k$.

Under these identifications~$g$ is precisely~$b_{T,x}$. To see this, restrict the first two complexes in the zigzag
\begin{equation*}
 M(L,I)\xleftarrow{\ \simeq\ } M(L\cup c,I)
       \longrightarrow M(s\cup k,s)
\end{equation*}
to~$T$ and~$c$, respectively, and the last to~$k$. The first two restrictions are excision equivalences since~$L=I\cup T$, $L\cup c=I\cup c$ and~$I\cap c=I\cap T=T\setminus\{x\}$. With~$T'=T\setminus\{x\}$ the resulting zigzag is
\begin{equation*}
 M(T,T')\xleftarrow{\ \simeq\ } M(c,T')
       \longrightarrow M(c,D)\longrightarrow M(k,D)\,.
\end{equation*}
Forgetting from~$T'$ to~$D$ commutes with restriction from~$c$ to~$T$. The two restrictions along~$T\to c$ relative to~$T'$ and to~$D$ are equivalences by the same marked horn. Thus this zigzag gives~\eqref{eq:by} after extension by zero from~$\cl x$. Naturality now gives~$f\lambda_{y,x}\simeq\lambda_u\,\Omega b_{T,x}$, identifying~$M(P_-,L)$ with~$M[Y]$.

\smallskip
\noindent\emph{Restoring the outer boundary.}
Set~$P'=P\setminus\{y\}$ and~$J_0=P'\cup c\cup A_+$. The inclusion~$P'\to J_0$ again attaches~$c$ missing~$k$ and~$A_+$ missing~$v$, since~$T$ and~$P_+$ are still present. It is therefore an equivalence. The restriction diagram
\begin{equation*}
\begin{tikzcd}[column sep=large]
 {M(P,P')} \arrow[d,"\sim"']& {M(J,J_0)}\arrow[l,"\sim"']\arrow[r]\arrow[d,"\sim"'] &{M(Z,s\cup v)}\arrow[d,"\sim"]\\
 {M(P_-,L)}&{M(A_-,L\cup c)}\arrow[l,"\sim"']\arrow[r]&{M[u]}
\end{tikzcd}
\end{equation*}
commutes. Its vertical maps are excision equivalences, using~$P_-\cap P'=L$, $A_-\cap J_0=L\cup c$ and~$u\cap(s\cup v)=s\cup k$. Thus the top row induces~$f$ under excision.

Finally, the composite
\begin{equation*}
 E\colon M[u]\xrightarrow{\ \simeq\ }M(Z,s\cup v)
          \longrightarrow M(Z,H)\xrightarrow{\mu_Z^*}M[w]
\end{equation*}
is an equivalence. The first map is extension by zero. The second uses the equivalence~$H\to s\cup v$ obtained by gluing the marked horn~$t\to v$ to~$s$ along~$D$. For the last map, both~$s\to w$ and~$s\to Z$ are equivalences, the latter by~$s\to u$ followed by adjoining~$v$ along the marked horn~$k\to v$. Since~$\mu_Z$ fixes~$s$, it too is an equivalence.

Forgetting the relative conditions~$P',J_0,s\cup v$ down to~$H$ in the top row gives the restrictions along~$i$ and~$j$. The homotopy~$\mu_P\simeq i^{-1}j\mu_Z$ therefore gives~$b_{P,y}\simeq Ef$. Taking~$\Phi=E\lambda_u$ proves the asserted homotopy. Applying~$\pi_{r-1}$ gives~\eqref{eq:criterion}, including~$r=1$ since a pointed equivalence induces a bijection on components.
\end{proof}
\subsection{Two orders on four cells}\label{sub:rows}

The same four-dimensional pattern enters both obstructions. Its two orders of composition come from~\cite[Examples 8.2.18--8.2.20]{comb}. We will also need a version with a specified intermediate $2$-cell. We describe both in terms of the alphabet of~\eqref{eq:alphabet}. The letters now denote distinct generating atoms. The relations~\eqref{eq:relations} will be used only to label the resulting shapes.

Put
\begin{equation*}
 A=P\gl1(Q\gl0 R)\gl1 S,\qquad B'=K\gl1 L\,.
\end{equation*}
The four kinds of $3$-generators expand one track or contract a pair of tracks,
\begin{equation}\label{eq:3gens}
\begin{aligned}
 \ell_i&\colon Q\Rightarrow X_i\gl1 Y,&
 r_j&\colon R\Rightarrow Z\gl1 H_j,\\
 u_i&\colon P\gl1(X_i\gl0 Z)\Rightarrow K,&
 v_j&\colon(Y\gl0 H_j)\gl1 S\Rightarrow L\,.
\end{aligned}
\end{equation}
We can perform an expansion followed by a contraction on either side of the picture. This gives the blocks
\begin{align*}
 V_i&=(P\gl1(\ell_i\gl0 Z))\gl2(u_i\gl1(Y\gl0 q))\,,\\
 W_j&=((Y\gl0 r_j)\gl1 S)\gl2((p\gl0 Z)\gl1 v_j)\,.
\end{align*}
The input and output of~$V_i$ are~$D=P\gl1(Q\gl0 Z)$ and~$D'=K\gl1(Y\gl0 q)$. Those of~$W_j$ are~$(Y\gl0 R)\gl1 S$ and~$(p\gl0 Z)\gl1 L$. In the first pair the intersection consists of the paths~$e,cq$ and their faces. In the second it consists of~$pb,f$ and their faces. These are exactly the respective $1$-boundaries, so both blocks are round.

Let~$\vbar,\wbar$ be single $3$-atoms parallel to~$V_i,W_j$ respectively. For a second choice of the middle block on the first side introduce
\begin{equation*}
 m\colon e\Rightarrow cq,\qquad x\colon D\Rightarrow m,\qquad
 x'\colon m\Rightarrow D',\qquad N=x\gl2 x'\,.
\end{equation*}
For~$V_*\in\{\vbar,N\}$ take the four $4$-atoms
\begin{equation*}
 F_0\colon V_0\Rightarrow V_*,\quad F_2\colon V_*\Rightarrow V_1,\quad
 F_1\colon W_0\Rightarrow\wbar,\quad F_3\colon\wbar\Rightarrow W_1\,.
\end{equation*}
All interiors just introduced are fresh. To insert a block or a comparison between blocks, use the contexts
\begin{equation}\label{eq:contexts}
\begin{aligned}
 V^j[D_*]&=(P\gl1(Q\gl0 r_j)\gl1 S)
   \gl2(D_*\gl1(c\gl0 H_j)\gl1 S)\gl2(K\gl1 v_j),\\
 W^i[D_*]&=(P\gl1(\ell_i\gl0 R)\gl1 S)
   \gl2(P\gl1(X_i\gl0 b)\gl1 D_*)\gl2(u_i\gl1 L)\,.
\end{aligned}
\end{equation}
The common $3$-molecule~$T_{ij}=V^j[V_i]=W^i[W_j]$ runs from~$A$ to~$B'$. To see the equality, expand the two occurrences of the blocks. The first two steps apply~$\ell_i,r_j$ on separate tracks, and the last two apply~$u_i,v_j$ on disjoint portions of the expanded diagram. Interchange within each pair gives the two expressions, with the same identified faces.

\begin{lemma}\label{lem:rows}
For either choice of~$V_*$ the rows below, pasted at level three, give the same molecule~$\cU(V_*)$ from~$T_{00}$ to~$T_{11}$.
\begin{equation}\label{eq:rows}
\begin{array}{c|c|cccc}
 j&\text{order}&\multicolumn{4}{c}{\text{layers}}\\ \hline
 0&0213&V^0[F_0]&V^0[F_2]&W^1[F_1]&W^1[F_3]\\
 1&1302&W^0[F_1]&W^0[F_3]&V^1[F_0]&V^1[F_2]
\end{array}
\end{equation}
Write~$M_i=\cl F_i$ and~$J=\cl Y\cup\cl Z$. The four~$M_i$ cover~$\cU(V_*)$, with
\begin{equation}\label{eq:inter}
 M_0\cap M_2=V_*,\qquad M_1\cap M_3=\cl\wbar,\qquad
 M_i\cap M_j=J\quad(i\ \text{even},\ j\ \text{odd})\,.
\end{equation}
\end{lemma}
\begin{proof}
The intermediate slices of the first row are~$V^0[V_*],T_{10},W^1[\wbar]$, and those of the second are~$W^0[\wbar],T_{01},V^1[V_*]$. During the $V$-steps the context retains~$r_j,v_j$ and their faces. During the $W$-steps it retains~$\ell_i,u_i$ and their faces. Each retained cell occurs in one of the four closed atoms. The middle blocks~$V_*,\wbar$ are the respective intersections of the even and odd pairs, since their interiors occur only at the corresponding seams.

In dimension two the even atoms have~$P,Q,Z,K,Y,X_i$ and also~$m$ in the subdivided case. The odd atoms have~$Y,R,S,Z,L,H_j$. Their common edges~$p,c,b,q$ occur in~$\cl Y\cup\cl Z$ and no $3$-cell belongs to both groups. Both~$Y$ and~$Z$ persist in every slice. Thus the repeated cells have been identified on the intervening seams in each order. This proves~\eqref{eq:inter}. Gluing the same closed atoms with these identifications gives the same signed incidences. The cell counts from dimension zero upwards are~$(3,8,12,10,4)$ for~$\cU(\vbar)$ and~$(3,8,13,11,4)$ for~$\cU(N)$.
\end{proof}

\subsection{Two cuts of a single relative class}\label{sub:twocuts}

Use~$U=\cU(N)$ and the markings of~\ssref{sub:cut}. Label~$m$ by~$\beta$ and all other generators through dimension two by their namesakes in~$B$. Equations~\eqref{eq:relations} and~\eqref{eq:beta} identify the values on both sides of each $3$-cell. All higher labels are identities. Thus~\eqref{eq:rows} gives a single labelled diagram over~$\Nd B$.

Under~\eqref{eq:hyp}, for any labelled pair~$(D_0,L_0)$ there is a natural bijection of pointed sets
\begin{equation}\label{eq:lifts}
 \pi_2 M(D_0,L_0)\ \cong\
 \{\text{lifts of the labelling to }\BG\text{ with zero weights on }L_0\}\,.
\end{equation}
To see naturality in the pair, display the target as a subscript on~$M$. The pointed functor~$X\mapsto M_X(D_0,L_0)$ preserves limits. Limits of pointed objects are created in the underlying category, mapping out of a fixed object preserves limits and the pullback defining the relative fibre commutes with these limits. Thus
\begin{equation*}
 \Omega^2 M_X(D_0,L_0)\simeq M_{\Omega^2_{\Nd B}X}(D_0,L_0)
    \simeq M_{\Nd\BG}(D_0,L_0)\,.
\end{equation*}
Mapping into either strict nerve gives a discrete space up to equivalence by~\lref{lem:strict}. Consequently the homotopy fibres over the labelling and its prescribed zero lift on~$L_0$ are computed by ordinary fibres of sets. Taking components gives~\eqref{eq:lifts}. In particular the two sides of every $3$-cell must have equal weights. Restriction and extension by zero in excision have their literal meanings under this identification. We use this identification only as a bijection of pointed sets, without identifying any group laws.

The original ends~$A,B'$ share the vertex~$1$ outside their common $1$-boundary. To make round slices take new $2$-globes~$g,h\colon e\Rightarrow f$ of value~$KL$ and set
\begin{equation*}
 l\colon g\Rightarrow A,\qquad r\colon B'\Rightarrow h,\qquad
 \widehat{D_*}=l\gl2 D_*\gl2 r\,.
\end{equation*}
The completed $3$-slices now have ends~$g,h$ meeting exactly on~$e\cup f$. Close the outside in turn with fresh $3$-globes~$s,t\colon g\Rightarrow h$ and form
\begin{equation*}
 C\colon s\Rightarrow\widehat T_{00},\qquad
 E\colon\widehat T_{11}\Rightarrow t,\qquad
 \cP=C\gl3\widehat U\gl3 E\,.
\end{equation*}
Both rows give the same labelled~$\cP$ since the added caps~$l,r$ are identified at every seam.

In row~$j$ cut immediately after~$F_0$. The intermediate slice is~$T_j^*=\widehat{V^j[N]}$. Among the $4$-cells in the prefix, namely~$C,F_0$ or~$C,F_1,F_3,F_0$, only~$F_0$ contains its output facet~$x$. Next cut~$T_j^*$ just after~$x$. The middle factor in~\eqref{eq:contexts} splits as
\begin{equation*}
 (x\gl1(c\gl0 H_j)\gl1 S)\gl2(x'\gl1(c\gl0 H_j)\gl1 S)\,.
\end{equation*}
The intermediate $2$-slice is
\begin{equation}\label{eq:Uj}
 U_j=m\gl1(c\gl0 H_j)\gl1 S\,.
\end{equation}
Of the three $3$-cells~$l,r_j,x$ of this prefix only~$x$ covers~$m$. The data for the two applications of~\lref{lem:cut} are
\begin{equation*}
\begin{array}{c|ccc|cc}
 \text{molecule}&\text{initial}&\text{cut}&\text{final}&\text{cell}&\text{facet}\\ \hline
 \cP&s&T_j^*&t&F_0&x\\
 T_j^*&g&U_j&h&x&m
\end{array}
\end{equation*}
In the first line the three slices meet pairwise in~$g\cup h$. In the second they meet pairwise in~$e\cup f$. The outside globes are fresh and the lower boundaries globular, so the middle slices, the two pieces at each cut and the full molecules are round.

\begin{theorem}\label{thm:double}
For every finite~$n\ge2$ and every nonzero abelian group~$\Gamma$, the pointed map~$(\Nd\rho\colon\Nd\BG\to\Nd B,\Nd\sigma_0)$ is not a double loop object in the diagrammatic slice. In particular~$\Dn$ and~$\Cat_n$ are not equivalent.
\end{theorem}
\begin{proof}
Assume~\eqref{eq:hyp}. Choose~$\alpha\ne0$ in~$\Gamma$. By~\eqref{eq:lifts} the lift of~$m$ of weight~$\alpha$ determines a class~$a\in\pi_2M[\cl m]$ distinct from the base point. Use the two fixed incidences~$m<x<F_0$ to define
\begin{equation*}
 a_1=\delta_{x,m}(a)\in\pi_1M[\cl x],\qquad
 a_0=\delta_{F_0,x}(a_1)\in\pi_0M[\cl F_0]\,.
\end{equation*}
Neither definition involves a row. Choose one merger~$w$ of~$\cP$ and one cap~$\cP\Rightarrow w$, shared by both rows. In particular the map~$b_{\cP,F_0}$ is fixed before choosing either cut. Use~\lref{lem:cut} first with~$(d,r)=(4,1)$ and then with~$(3,2)$. At the second cut the outer cap must be the very cap~$k_j\Rightarrow T_j^*$ used for the intermediate slice at the first cut. This is the reason for allowing both orientations. We obtain, for each~$j$,
\begin{equation}\label{eq:zero}
 (b_{\cP,F_0})_*a_0=0
 \quad\Longleftrightarrow\quad(b_{T_j^*,x})_*a_1=0
 \quad\Longleftrightarrow\quad(b_{U_j,m})_*a=0\,.
\end{equation}

On~$U_j$ put weight~$\alpha$ on~$m$ and zero on all other $2$-cells. In the cap from a fresh $2$-globe to~$U_j$ the globe must have the weight of the composite in~\eqref{eq:Uj}. By~\eqref{eq:mult} this is~$j\alpha$, which is zero precisely for~$j=0$. The unique extension computes the inverse horn restriction by~\eqref{eq:lifts}. There is no constraint requiring the lift of~$\beta$ on~$m$ to equal the composite of zero-weight lifts of~$P,Q,Z$. The atom~$\cl m$ contains its boundary and the single generating $2$-cell~$m$.

The last test in~\eqref{eq:zero} holds for~$j=0$ and fails for~$j=1$. No identification of the two rows' comparison equivalences~$\Phi$ is needed. Each preserves and detects the base component. The first test uses the same class and the same map in both rows, a contradiction. By~\lref{lem:deloop} and~\pref{prop:rigidity} this excludes any equivalence of the two theories.
\end{proof}

\begin{corollary}[A finite test over $\mathbb F_2$]\label{cor:finite}
For every finite~$n\ge2$ the projection
\[
 \rho\colon B_{\mathbb F_2}\longrightarrow B
\]
with its zero section is a double loop object in~$(\Cat_n)_{/B}$, whereas its marked diagrammatic nerve is not a double loop object in~$(\Dn)_{/\Nd B}$. Both strict $2$-categories are gaunt and finite. Each has three objects and twenty arrows. Counting identities, $B_{\mathbb F_2}$ has $92$ two-cells and~$B$ has $89$.
\end{corollary}
\begin{proof}
Use the additive group of~$\mathbb F_2$ as the coefficient group in~\lref{lem:deloop}. The endomorphisms acting on a nonzero fibre are zero and the identity. The only nontrivial factorization of a suffix gives the same endomorphism, since multiplication by~$j$ followed by the identity is multiplication by~$j$. Thus the construction applies directly, including its replacement of each nonzero fibre by~$K(\mathbb F_2,2)$.

For the obstruction take the unique nonzero weight on~$m$. Over~$U_j$ all other generating weights are zero. The lift of the merger in the cap has weight $j\cdot1$, which is zero for~$j=0$ and nonzero for~$j=1$. If a double delooping existed, \eqref{eq:zero} would put~$(b_{\cP,F_0})_*a_0$ in the base component for~$j=0$ and outside it for~$j=1$, although both the class and the map are fixed. This is the argument of~\tref{thm:double} with these coefficients. It uses only the distinction between the zero and nonzero lifts. In particular, it does not require the bijection in~\eqref{eq:lifts} to be additive.

We give the count to specify the size of the test. The arrows are the three identities, eight generators and nine two-letter paths. Each of the hom categories~$B(0,1)$ and~$B(1,2)$ has seven morphisms, namely three identities, three elementary steps and one long arrow. In~$B(0,2)$ the full subcategory on the nine two-letter paths is isomorphic to~$B(0,1)\times B(1,2)$. Indeed a path within this grid consists of steps on the two tracks. Interchange moves all first-track steps before all second-track steps. Projecting back to the tracks gives the inverse description, since no path in the grid can enter~$e$ or leave~$f$, and the relations involving those endpoints cannot apply there. This accounts for $49$ morphisms.

Eliminate~$K,L$ using~\eqref{eq:relations}. Every path from~$e$ into the grid begins with~$P$. Before imposing the relation
\[
 P(X_0 Z)=P(X_1 Z)
\]
there are $4\cdot3=12$ choices, the product of the numbers of arrows out of~$a$ and~$b$ in the two tracks. This relation and its postcomposites identify one pair at~$pq$ and one at~$pd$. At~$cq$ and~$cd$ the two choices already agree by~$X_iY=Q$. These are all possible postcomposites, and the remaining relation involving~$S$ ends at~$f$. Hence ten paths remain. Dually, for paths from the grid to~$f$, the relation $(YH_0)S=(YH_1)S$ and its precomposites remove one choice at~$pq$ and one at~$aq$. At~$pb$ and~$ab$ equality already follows from~$ZH_j=R$. This leaves ten of the $3\cdot4$ paths. Every path from~$e$ to~$f$ now factors through~$P$, a grid path from~$ab$ to~$cd$, and~$S$. Each track has a unique long arrow, so all such paths represent~$P(QR)S$.

Adding the identity two-cells on~$e,f$ and on the three identity arrows gives
\[
 |B_2|=3+2\cdot7+49+10+10+1+2=89.
\]
Exactly one two-cell goes from~$e$ to each of~$cq,cd,f$. Each has two lifts, and every other two-cell has just one. Thus~$|(B_{\mathbb F_2})_2|=89+3=92$.
\end{proof}

\section{A five-sphere and the localized theory}\label{sec:sphere}

An obstruction to an equivalence need not survive localization. For~$4\le n<\infty$ we therefore compute what one of the prescribed inversions does to the space of global points. Take~$U=\cU(\vbar)$ from~\ssref{sub:rows}, with its 37 cells, without the relations in~$B$. This molecule has dimension four, so its spine occurs in every one of these dimensions. The two complete pastings in~\eqref{eq:rows} both represent~$\id_U$ in~$D(U)$.

The middle two layers of the first row explain the frame convention in~\ssref{sec:spines}. We have~$r(U)=3$ by~\eqref{eq:inter}. Every submolecule has acyclic maximal $3$-flow graph, by codimension-one layering in dimension four and vacuously in lower dimensions~\cite[Corollary 4.3.9]{comb}. Yet
\begin{equation*}
 V=V^0[F_2]\gl3 W^1[F_1]\sqsubseteq U
\end{equation*}
has~$r(V)=2$. Its only $4$-cells are~$F_2,F_1$, whose closures meet in~$J$ of dimension two. Any other maximal cell has dimension at most three and thus meets a distinct maximal atom in dimension at most two. In the maximal $2$-flow graph, $Y$ gives~$F_2\to F_1$ and~$Z$ gives~$F_1\to F_2$. Thus the test at the ambient index misses a cycle~\cite[Example 8.2.18]{comb}.

\begin{theorem}\label{thm:high}
In any reflective localization of~$\Cat_n$ inverting~$\spn_U$, the space of maps from the terminal object to any object is $4$-truncated. This holds for each of the three spine conventions. No such localization is equivalent to~$\Dn$.
\end{theorem}

For a space-valued presheaf~$F$ on~$\Theta_n$ write~$|F|=\colim_{\Theta_n^{\op}}F$. This computes groupoid completion after reflection. Indeed every constant presheaf~$cK$ on a space~$K$ satisfies the Segal and completeness conditions and
\begin{equation*}
 \Map(F,cK)\simeq\Map(|F|,K)\,.
\end{equation*}
The same formula applies after Segal reflection alone. In particular each representable has contractible realization. All colimits of spaces are homotopy colimits. We use that unions of subpresheaves of discrete presheaves are homotopy pushouts over the intersections, as is seen objectwise.

\subsection{Two proper subcomplexes}

Remove the two odd generators and their middle $3$-atom, or the two even generators and theirs. Put
\begin{equation*}
 U_V=U\setminus\{\wbar,F_1,F_3\},\qquad
 U_W=U\setminus\{\vbar,F_0,F_2\},\qquad
 C=N(U_V)\cup N(U_W)\subseteq N(U)\,.
\end{equation*}
We distinguish the classifying space~$\|E\|$ of the underlying cell poset of~$E$ from~$|N(E)|$. These agree on the two pieces, but their behaviour on the union will be different.

\begin{lemma}\label{lem:pieces}
For every closed subcomplex~$E$ of either~$U_V$ or~$U_W$ there is a natural zigzag of equivalences~$|N(E)|\simeq\|E\|$.
\end{lemma}
\begin{proof}
For each~$k$ the table gives heights of $k$-cells. The column headings are heights. Unlisted $3$-cells can be given arbitrary heights.
\begin{equation*}
\begin{array}{c|ccccc}
 k&0&1&2&3&4\\ \hline
 0&0&1&2&&\\
 1&e&a,b&p,q&c,d&f\\
 2\ (U_V)&P,Q,R,S&X_i,H_j,Z&Y&K,L&\\
 2\ (U_W)&P,Q,R,S&X_i,H_j,Y&Z&K,L&\\
 3\ (U_V)&\ell_0,u_0&\vbar&\ell_1,u_1&&\\
 3\ (U_W)&r_0,v_0&\wbar&r_1,v_1&&
\end{array}
\end{equation*}
In each closed atom of dimension greater than~$k$, every $k$-input has smaller height than every $k$-output. This follows from~\eqref{eq:alphabet}, \eqref{eq:3gens} and the two middle boundaries. In particular~$\vbar$ takes~$P,Q,Z$ to~$K,Y$, while~$\wbar$ takes~$Y,R,S$ to~$Z,L$. The two rows for~$k=2$ reflect the opposite constraints on~$Y,Z$. Along a $k$-flow cycle the successive shared faces would have strictly increasing heights. Hence each piece, and each~$E$, is dimension-wise acyclic. For a local embedding~$M\to E$ and a submolecule~$V\sqsubseteq M$, the composite~$V\to E$ is again a local embedding. Thus~$V$ is dimension-wise acyclic by~\cite[Corollary 8.3.20]{comb}. The maximal flow graphs are subgraphs of the corresponding flow graphs, so~\lref{lem:atomcolim} applies.

It follows that the left map in the natural zigzag
\begin{equation}\label{eq:pieces}
 |N(E)|\ \longleftarrow\ \hocolim_{x\in E}|N(E_x)|
       \ \longrightarrow\ \|E\|
\end{equation}
is an equivalence. In particular~$|N(-)|$ takes closed unions inside either piece to homotopy pushouts. Indeed the middle expression does so, since every chain of a union of downsets lies in one of them.

For the right map we prove by induction on dimension that~$|N(A')|$ is contractible for each closed atom~$A'$ in these pieces. The point case is immediate. The poset space of any molecule is contractible by induction on pastings, since closed atoms have a greatest cell and the interfaces are lower-dimensional molecules. Thus by~\eqref{eq:pieces} every lower-dimensional molecule embedded as a closed subcomplex already has contractible nerve realization.

We claim that for a $d$-atom~$A'$ the classifying map of its top gives an ordinary pushout of presheaves
\begin{equation}\label{eq:top}
 N(A')= N(\partial A')\amalg_{\partial G_d}G_d\,,
\end{equation}
where~$\partial G_d$ now means the union of the two representable faces. A diagram in~$A'$ containing the top cell cannot have a first nonunit pasting involving that generator. To see this, a molecule of dimension greater than~$k$ has a $k$-input which is an input of a $(k+1)$-cell. For an atom use its input side recursively down to dimension~$k+1$. In a reduced pasting tree follow the left factor for cuts at levels at least~$k$, and a factor of dimension greater than~$k$ for lower cuts. The output assertion is dual. A first nonunit $k$-pasting after the top generator would therefore make a $k$-output of~$A'$ an input of a $(k+1)$-cell of~$A'$, excluded by the definition of the output boundary. This argument applies to local embeddings because each individual closed atom embeds. The input argument rules out a preceding factor.

Consequently in~\eqref{eq:activefactor} any principal diagram containing the top reduces to~$\id_{A'}$. The reduced shape must be~$G_d$, since a nonglobular sum would split it nontrivially. The two globular faces at each lower level are distinct, so the classifying map embeds this representable, meeting the boundary nerve precisely in~$\partial G_d$. This proves~\eqref{eq:top}.

The map~$|\partial G_d|\to|N(\partial A')|$ is an equivalence. Decompose both boundaries into two sides along their common boundary, and repeat on the intersection down to the two vertices. At every stage the map from a globe to the corresponding lower-dimensional molecule is an equivalence on realization by induction, and the gluings are homotopy pushouts by~\eqref{eq:pieces}. Now~\eqref{eq:top} gives~$|N(A')|\simeq|G_d|\simeq *$, finishing the induction.
\end{proof}

\begin{proposition}\label{prop:source}
Both~$|C|$ and~$|\Sp U|$ are contractible, for any of the three choices of~$\Sp$.
\end{proposition}
\begin{proof}
The intersection defining~$C$ is~$N(U_V\cap U_W)$ by supports. Apply~\lref{lem:pieces} to the two pieces and the intersection. Their poset spaces glue to~$\|U\|\simeq *$. The space-valued colimit of the atom nerves also realizes to~$\|U\|$ since each closed atom belongs to one of the pieces.

For the ordinary colimit set
\begin{equation*}
 D_V=N(M_0)\amalg_{N(\cl\vbar)}N(M_2),\qquad
 D_W=N(M_1)\amalg_{N(\cl\wbar)}N(M_3)\,.
\end{equation*}
By~\eqref{eq:inter} the colimit is~$D_V\amalg_{D_J}D_W$, with
\begin{equation*}
 D_J=N(\cl Y)\amalg_{N(\{1\})}N(\cl Z)\,.
\end{equation*}
Indeed the indexing downsets of the two groups intersect in~$J$, the two globes meeting at vertex~$1$. Each map from~$D_J$ is monic by supports. For the image convention replace~$D_J$ by~$N(J)$, also by supports. In particular~$Y\gl0 Z$ occurs separately in the two groups before passage to the image. Both choices of the interface, and both~$D_V,D_W$, have contractible realization by~\lref{lem:pieces} and gluing along monomorphisms. This proves the assertion.
\end{proof}

\subsection{The diagrams missing from the two pieces}

Call~$F_0,F_2$ even and~$F_1,F_3$ odd. A diagram is \emph{mixed} if it contains generators of both parities. We need to control all local embeddings, including possible repeated occurrences of a generator.

\begin{lemma}\label{lem:mixed}
A diagram in~$D(U)$ lies outside~$D(U_V)\cup D(U_W)$ exactly when it is mixed. Every mixed diagram has successive ends~$(0,2)$, $(e,f)$ and~$(A,B')$. Every decomposition into layers with one $4$-generator per layer is a segment of one of the rows in~\eqref{eq:rows} crossing the middle vertex. It has no nonunit cut in dimensions zero, one or two.
\end{lemma}
\begin{proof}
A pasting of $d$-cells can be read one $d$-generator at a time with lower-dimensional contexts. Expand a pasting at an index below~$d-1$ by interchange, whiskering each step with the unchanged factors. This also follows from codimension-one layering~\cite[\S 4.3]{comb}. The word of top boundary generators changes at each step by substitution, with multiplicities counted.

\emph{Incompatible middle blocks.} No $3$-diagram contains both~$\vbar$ and~$\wbar$. Such a diagram would have $1$-ends~$e,f$, since no $2$-step produces~$e$ or consumes~$f$, and neither has room for a horizontal context. The $2$-diagrams from~$e$ to~$f$, before imposing~\eqref{eq:relations}, are
\begin{equation}\label{eq:words}
 KL,\quad K(YH_j)S,\quad P(X_i Z)L,\quad P(DE)S,\qquad
 D\in\{Q,X_iY\},\quad E\in\{R,ZH_j\}\,.
\end{equation}
Indeed the first step is~$K$ or~$P$, the last~$L$ or~$S$. Between them the independent tracks~$a,p,c$ and~$b,q,d$ allow just the indicated steps or the shortcuts~$Q,R$. Interleavings on disjoint tracks coincide by interchange. This gives~$1+2+2+9=14$ possibilities. If~$\vbar$ acts first, its input uses~$Z$, precluding~$R$ in that state. No $3$-generator produces~$R$, which~$\wbar$ needs. If~$\wbar$ acts first its input uses~$Y$, precluding~$Q$, which~$\vbar$ needs.

In a diagram with even but no odd generators an occurrence of~$\wbar$ would persist through all $3$-slices, including one containing~$\vbar$ at an even step. This is impossible, and the odd case is symmetric. A diagram with neither parity cannot contain both barred generators by the same incompatibility. This proves the first assertion.

\emph{Common ends.} Some slice of a mixed diagram contains~$\vbar$ and another contains~$\wbar$. All slices share the same lower ends, hence~$0,2$ and~$e,f$. For the first slice the $2$-input must contain~$P,Q$ and the output must contain~$K$. For the second the corresponding requirements are~$R,S$ and~$L$. None of the four required inputs is created by a $3$-step, and neither required output is consumed. Formula~\eqref{eq:words} forces~$A,B'$.

There are exactly eight $3$-diagrams from~$A$ to~$B'$,
\begin{equation*}
 T_{ij},\qquad D_j=V^j[\vbar],\qquad E_i=W^i[\wbar]\qquad(i,j\in\{0,1\})\,.
\end{equation*}
Without a barred generator both expansions~$\ell_i,r_j$ must precede either contraction~$u_i,v_j$. The two expansions commute and so do the contractions. With~$\vbar$ present, $Q$ must be reserved for it, $r_j$ must supply~$Z$, and~$v_j$ finishes the word. With~$\wbar$ the order is~$\ell_i,\wbar,u_i$. These substitutions determine the layers including their contexts. In~\eqref{eq:words} each of~$Q,R$ occurs at most once. For an expansion at one of these occurrences, a step on the other track may be moved past it by interchange, so its placement introduces no further choice. The remaining $3$-generators span~$0$ to~$2$ and consume the unique occurrence of~$P$ or~$S$. In the first case the rest of the two track words determines the suffix, and in the second it determines the prefix. Thus the list is exhaustive. Its eight entries have distinct supports.

\emph{The two chains.} The one-generator $4$-steps between these slices are exactly
\begin{equation}\label{eq:chains}
\begin{tikzcd}[row sep=0.65em,column sep=2.8em]
 &D_0\arrow[r,"2"]&T_{10}\arrow[r,"1"]& E_1\arrow[dr,"3"]&\\
 T_{00}\arrow[ur,"0"]\arrow[dr,"1"']&&&& T_{11}\\
 &E_0\arrow[r,"3"']&T_{01}\arrow[r,"0"']&D_1\arrow[ur,"2"']&
\end{tikzcd}
\end{equation}
A step at~$F_i$ must replace the specified source block by its target, with all its contexts unchanged. To check that the displayed graph includes every possibility, use interchange to write the context of the single $4$-generator in the order of~\eqref{eq:context}, starting at dimension zero. The $3$-contexts act by units since there is just one generator. An even generator runs from~$e$ to~$cq$ at level one. The only continuations to~$f$ are~$(c\gl0 H_j)\gl1 S$. The slice~$D_j$ then fixes the preceding and following $2$-contexts to act by~$r_j,v_j$. For an odd generator the possible preceding $1$-contexts are~$P\gl1(X_i\gl0 b)$, and~$E_i$ fixes the $2$-contexts to act by~$\ell_i,u_i$. There is no further $0$-context. These are exactly~\eqref{eq:contexts}. Numbering positions from zero, the mixed segments have endpoints~$a<2<b$. Each row contributes four such segments. The full segments agree by~\lref{lem:rows}, and the other six are distinguished by their ends.

Finally, in a lower cut separating the two parities into unmixed factors we could choose a $3$-slice containing~$\vbar$ in one and a slice containing~$\wbar$ in the other. Their lower ends allow pasting along the cut, contradicting incompatibility. If one factor is mixed, the other must precede~$0,e,A$ or follow~$2,f,B'$ in the cut dimension. These are extremal. In particular no $3$-rewrite ends at~$A$ or starts at~$B'$. A nonunit higher factor would still require a nonidentity step in the next dimension, since the generating boundaries in that dimension all have positive size. This excludes the remaining cuts.
\end{proof}

\subsection{The nerve and its realization}

The rows give two subpresheaves~$R_1,R_2$ of~$N(U)$ represented by~$\Sigma^3[4]$, the threefold suspension of the ordinal~$[4]$. The strict functors are injective. The opposed ends in the first three dimensions are distinct, the five $3$-slices of a row are distinct and different intervals have different endpoints.

\begin{lemma}\label{lem:cover}
We have
\begin{equation*}
 N(U)=C\cup R_1\cup R_2,\qquad R_1\cap R_2=G_4,\qquad C\cap G_4=\partial G_4\,.
\end{equation*}
In either row~$C\cap R_i$ consists of the two suspended faces on vertices~$012$ and~$234$ meeting in the suspended vertex~$2$.
\end{lemma}
\begin{proof}
The support of the principal composite contains all the supports of a section, by the pasting rule. For a section outside~$C$, the principal diagram in~\eqref{eq:activefactor} is therefore mixed. A split of the reduced shape~$\eta$ at level~$0,1$ or~$2$ would yield a nonunit split of that diagram. Indeed the active monomorphism preserves nonidentity cells and the local embedding preserves their dimensions. This contradicts~\lref{lem:mixed}.

In the wreath description~$[r](\eta_1,\ldots,\eta_r)$ the outer string must have length one. It is nonempty since the composite has dimension four. Repeating inside the next two hom categories again gives length one. There are no nonidentity cells above dimension four. Thus~$\eta=\Sigma^3[r]$ for some~$r\ge1$. Its successive intervals refine to a path of~\eqref{eq:chains}. If an interval is the common full composite, it already occupies the whole path. Otherwise the refinements concatenate on a single row. Indeed the only vertices shared by the two rows are the source and the sink, so a nonempty path cannot switch rows. Choosing the endpoints of the intervals on that row gives the required factorization through~$\Sigma^3[4]$. Precomposing with the collapse in~\eqref{eq:activefactor} also covers the original section.

The common $3$-slices are~$T_{00},T_{11}$. The only common nonidentity $4$-arrow is the full composite~$\id_U$, with the common lower globular boundary. This gives~$G_4$, whose boundary lies in~$C$ and whose principal cell is mixed. In one row the principal interval lies in~$C$ precisely when it does not cross the middle vertex. All its subintervals then belong to the same half. A section of lower dimension factors through a suspended vertex or its boundary. This gives the stated two faces and their intersection.
\end{proof}

\begin{theorem}\label{thm:five}
For each of the three spine conventions and every finite~$n\ge4$, groupoid completion takes the spine map of~$U$ to a map
\begin{equation*}
 |\Sp U|\simeq *\longrightarrow S^5\simeq|N(U)|\,.
\end{equation*}
\end{theorem}
\begin{proof}
By~\pref{prop:source} both~$|\Sp U|$ and~$|C|$ are contractible. By~\lref{lem:cover} each~$R_i$ is representable and~$C\cap R_i$ is a union of two representables over a representable. Thus~$|C\cup R_i|$ is contractible. The two pieces meet in~$C\cup G_4$. Since the boundary of a globe consists of its two faces glued along their common boundary, starting with the two endpoints of~$G_1$, we have~$|\partial G_4|\simeq S^3$. The two homotopy pushouts are therefore
\begin{align*}
 |C\cup G_4|&\simeq *\amalg^h_{S^3}*\simeq S^4\,,\\
 |N(U)|&\simeq *\amalg^h_{S^4}*\simeq S^5\,.
\end{align*}
All unions are along monomorphisms. The second suspension comes from the two distinct rows sharing the very same composite.
\end{proof}

\subsection{Global points after localization}

The terminal object is~$G_0$, so the space of global points of~$X$ is~$X(G_0)$. We explain why locality of~$X$ controls maps into the constant presheaf on this space. A monomorphism of spaces is a map with empty or contractible homotopy fibres.

\begin{lemma}\label{lem:constant}
If~$X$ is a complete $\Theta_n$-space and~$K=X(G_0)$, the canonical map~$cK\to X$ is a monomorphism. If~$X$ is local for~$P\to Q$ and~$|P|$ is contractible, then~$\Map(|Q|,K)\to\Map(|P|,K)$ is an equivalence.
\end{lemma}
\begin{proof}
By completeness the identity operation identifies~$X(G_{i-1})$ with a union of components of~$X(G_i)$~\cite[\S 11.14 and Corollary 11.17]{rezk}. Iterating proves monicity on globes. The Segal presentations of both presheaves on globular sums are limits, which preserve monomorphisms.

In the natural restriction square
\begin{equation*}
\begin{tikzcd}[column sep=large]
 {\Map(Q,cK)}\arrow[r]\arrow[d]&{\Map(P,cK)}\arrow[d]\\
 {\Map(Q,X)}\arrow[r,"\sim"']&{\Map(P,X)}
\end{tikzcd}
\end{equation*}
both vertical maps are monic. The bottom arrow is an equivalence, so the upper arrow is monic by cancellation. It is surjective on components because any map~$|P|\to K$ is homotopic to a constant map and thus extends up to homotopy over~$|Q|$. This proves the assertion.
\end{proof}

\begin{lemma}\label{lem:allspaces}
Every space occurs as~$\Map_{\Dn}(1,Y)$ for some~$Y$.
\end{lemma}
\begin{proof}
Passing from dimension~$n$ to zero in the inductive marked model adds the remaining positive-dimensional triviality extensions and leaves the cylinder and cofibrations unchanged~\cite[Theorem 1.14 and \S 3.24]{models}. The identity towards dimension zero is left Quillen. On zero-fibrant objects the derived counit is represented by the identity since all objects are cofibrant. Thus the derived right adjoint is fully faithful and preserves the terminal object. Use~$\mathcal D_0\simeq\cS$ and~$\Map_{\cS}(*,K)\simeq K$.
\end{proof}

\begin{proof}[Proof of \tref{thm:high}]
The terminal object is local. The inclusion of local objects is fully faithful, so the space of global points of a local object~$X$ is still~$K=X(G_0)$. By~\tref{thm:five} and~\lref{lem:constant} the evaluation map
\begin{equation*}
 \Map(S^5,K)\longrightarrow K
\end{equation*}
is an equivalence. Its fibre at~$x$ is~$\Omega_x^5 K$. Thus~$\pi_i(K,x)=0$ for every~$i\ge5$ and every base point. By~\lref{lem:allspaces} the diagrammatic theory realizes~$K(\Z,5)$ as a space of global points. An equivalence preserves the terminal object and its mapping spaces, giving the asserted obstruction.
\end{proof}

\paragraph{Finite calculations.}
Run \texttt{python3 anc/verify.py} from the source directory using the Python standard library. The script checks the integer weight rules symbolically, enumerates the two composition tables over~$\mathbb F_2$, generates the supports in the two molecules of~\ssref{sub:rows} and tests the incidences in both orientations of the cuts. For~$B_{\mathbb F_2}$ it tests $1111$ vertically composable triples, $417$ horizontally composable triples and $874$ interchange squares. For~$U$ the numbers of supports in dimensions zero through four are~$3,17,170,250,85$. Of the $4$-dimensional supports, seven meet both parities. The proofs above use the explicit descriptions of the diagrams and do not require these enumerations.

\appendix
\section{Contractibility of subdivisions}\label{sec:subdivisions}

We prove the subdivision result used in~\lref{lem:atomcolim}. The idea is to compare two kinds of subdivision at a fixed level~$k$. One divides the whole diagram into successive layers at~$k$. The other cuts it into blocks at levels below~$k$. A layer may pass through several blocks at once. Restricting its cut to each block gives a least common refinement. This is the only pair of types for which we need such a refinement.

\begin{proposition}\label{prop:contract}
Let~$M$ be a molecule which is not an atom. Suppose that for every submolecule~$V\sqsubseteq M$ its maximal $r(V)$-flow graph is acyclic. Then the poset~$\Sd M$ of nontrivial subdivisions is contractible.
\end{proposition}

\begin{proof}
We use the description of subdivisions by active monomorphisms in~\cite[Definition 2.40 and \S 2.43]{pasting}. Put~$r=r(M)$ and~$d=\dim M$. Then~$0\le r<d$. A subdivision expresses~$M$ as a globular sum of principal diagrams of submolecules, one for each maximal globe in the indexing shape. Indeed the active map exhibits the composite as~$\id_M$, so the indicated pieces glue with no further identifications, as in~\lref{lem:inert}. Conversely such an expression defines a subdivision if each maximal globe is sent to a diagram of the same dimension. The resulting active map is monic by~\lref{lem:inert}, hence nondegenerate. In any factorization of subdivisions the intervening map is monic and active by~\lref{lem:inert}. Consequently a refinement decomposes the finer indexing shape into submolecules corresponding to the maximal globes of the coarser shape. Each submolecule is again a globular sum~\cite[Lemma 2.33]{pasting}.

\smallskip
\noindent\emph{Layers and orders.}
For~$r\le k<d$, a $k$-pre-layering is a decomposition~$M=M_1\gl k\cdots\gl k M_s$ with~$\dim M_i>k$, allowing~$s=1$. It is determined by the ordered partition of the maximal cells of dimension greater than~$k$ into the layers in which they occur. The possible partitions are exactly those weakly increasing on every edge of the maximal $k$-flow graph. For injectivity~\cite[Proposition 2.13]{pasting}, if~$E_i$ is the $i$th part then
\begin{equation*}
 M_i=\partial_k^-M_i\cup\bigcup_{x\in E_i}\cl x,\qquad
 \partial_k^-M_1=\partial_k^-M,\qquad
 \partial_k^-M_{i+1}=\partial_k^+M_i\,.
\end{equation*}
Indeed all maximal cells of a layer of dimension at most~$k$ are in its input. A $k$-cell shared across layers belongs to the output of the earlier layer and the input of the later one. The signs persist in the incident maximal atoms by the boundary formula, giving the order constraint.

By~\cite[Propositions 4.3.8, 4.3.11 and Corollary 8.1.5]{comb}, the graph is acyclic and each linear extension gives a layering with one such cell per layer. Order each part by a linear extension and then merge the consecutive layers of that part. This realizes the given partition, and grouping parts realizes every coarsening. The same argument applies to any submolecule~$V$ with~$r(V)\le k<\dim V$.

\smallskip
\noindent\emph{Forgetting the last level.}
Let~$S_k^+$ consist of subdivisions whose shapes are built from globes using only~$\gl h$ with~$h\le k$. Equivalently, in the wreath description every string of length at least two has depth at most~$k$, counting the outer string at depth zero. This follows recursively since a $0$-pasting concatenates strings and a positive $h$-pasting pastes entries at~$h-1$. Conversely one reads off such a pasting from the strings. Write~$S_k=S_k^+\setminus\{\mu_M\}$, so~$S_{-1}=\varnothing$ and~$S_{d-1}=\Sd M$. For a subdivision~$a\in S_k^+$ there is a greatest member~$Ra\in S_{k-1}^+$ below it. On its indexing shape retain all strings down to depth~$k$ and replace each string at that depth by its principal globe. More precisely, at~$k=0$ take the principal globe. At~$k>0$ keep the outer string~$[m](\theta_1,\ldots,\theta_m)$ and apply the construction for~$k-1$ to every~$\theta_i$, keeping a point unchanged.

Denote the reduced shape of~$\theta$ by~$R_k\theta$. The map~$\epsilon_\theta\colon R_k\theta\to\theta$ takes the new globes to the principal cells of the corresponding strings. It is active and monic by~\lref{lem:inert}, since each new globe has the dimension of its string. Reduction respects the boundaries and pastings at~$h<k$ by the same recursion on entries.

We verify the universal property just for active maps. Every active map~$\phi\colon\xi\to\theta$ from a shape using only levels below~$k$ factors through~$\epsilon_\theta$. At~$k=0$ the source is a globe, so its generator selects the principal cell of~$\theta$, possibly extended by identities. For~$k>0$ write~$\xi=[p](\xi_i)$ and~$\theta=[m](\theta_j)$. The outer ordinal map~$f$ preserves endpoints, and for each~$f(i-1)<j\le f(i)$ the entry map~$\xi_i\to\theta_j$ is active. Indeed the principal composite must traverse the whole target and have the principal cell in every entry. Each~$\xi_i$ uses levels below~$k-1$, so the entry maps factor through~$R_{k-1}\theta_j$ by induction. An empty interval requires no entry map. The resulting factorization is unique by monicity. Neither the induction nor the assertion requires the entry maps to be monic.

Apply this to the intervening map whenever~$v\in S_{k-1}^+$ lies below~$a$. We get~$v\le Ra=a\epsilon_\theta$, proving maximality and hence monotonicity of~$R$. In particular~$Ra=\mu_M$ exactly when the shape of~$a$ is a single globe or a string of globes joined only at~$k$.

\smallskip
\noindent\emph{The common refinement.}
Partition~$S_k$ into the lower set~$B=\{b\mid Rb=\mu_M\}$ and its complement~$A$. Thus~$B$ is the poset of $k$-pre-layerings with at least two layers. In fact an active monomorphism between pure $k$-strings cuts the target into consecutive nonempty intervals. Conversely, merging consecutive layers gives such a map by taking the principal cells of the intervals. Put~$V=S_{k-1}$. For~$b\in B$ and~$v\in V$ we claim that their least upper bound in~$S_k$ exists and satisfies
\begin{equation}\label{eq:joinposet}
 R(b\vee v)=v\,.
\end{equation}

Write~$P_x$ for the blocks of~$M$ selected by the maximal globes~$x$ of~$v$. These blocks are glued below~$k$. Each maximal cell above~$k$ belongs to a unique block, and all maximal cells of a block above~$k$ remain maximal in~$M$. Different blocks share no $k$-cell. If two distinct maximal atoms in one block shared a face above~$k$, their tops would still be maximal in~$M$, contradicting~$r(M)\le k$. Thus every block of dimension greater than~$k$ has frame dimension at most~$k$, and its maximal $k$-flow graph is the restriction of that of~$M$. Restrict the partition of~$b$ to this block and delete empty parts. By the layer description it gives a unique $k$-pre-layering there. Replace~$x$ by the string of principal globes of these layers. Leave the blocks of dimension at most~$k$ unchanged. The gluings below~$k$ are unchanged, and this defines~$w\in S_k$ with~$Rw=v$.

To construct the map witnessing~$b\le w$, work in the indexing shape of~$w$. For position~$i$ use the local globe for layer~$i$ wherever that layer is present. Elsewhere use the current $k$-boundary as a unit, keeping lower blocks constant. The largest dimension of the nonempty local layers is exactly~$d_i=\dim M_i>k$, since every maximal cell above~$k$ belongs to a unique block. Extend the entries by identities to dimension~$d_i$ and compose at the lower interfaces of~$v$. These composites have matching $k$-ends between successive positions. They define a map from the indexing shape of~$b$ to that of~$w$, active by interchange. Its composite with~$w$ has the same ordered partition as~$b$, so by uniqueness of the layers it is~$b$.

Suppose now that~$z\colon y\psi\to N(M)$ refines both~$b$ and~$v$ in~$S_k$. The factorization of~$v$ through~$z$ decomposes~$\psi$ into blocks~$\psi_x$ at the same lower interfaces. The factorization of~$b$ cuts~$\psi$ into $k$-layers. These two decompositions admit a simultaneous subdivision inside~$\psi$, allowing $k$-units.

Indeed, suppose that a globular sum has two expressions
\begin{equation*}
 C\gl h D=L_1\gl k\cdots\gl k L_s\,,\qquad h<k\,.
\end{equation*}
Write~$L_i=C_i\gl h D_i$ so that the vertical strings of the~$C_i$ and~$D_i$ give~$C$ and~$D$, respectively. To construct the split for~$h=0$, observe that all~$L_i$ have the same outer string length since~$k>0$. Split each string at the last vertex of~$C$. For~$h>0$ both pastings operate entrywise on the outer string. Apply the same construction in each entry at~$h-1<k-1$, leaving a point unchanged. Repeating along the lower pastings of~$v$ cuts every~$\psi_x$ into a string~$(\psi_{xi})_{i=1}^s$.

Under~$z$ the principal diagram of~$\psi_x$ is~$P_x$, and the pieces~$\psi_{xi}$ of dimension at most~$k$ give units. All others retain dimension greater than~$k$ by monicity. In position~$i$ their maximal cells above~$k$ are precisely those from layer~$i$ of~$b$ belonging to the corresponding block, since recomposition gives that global layer and the blocks meet below~$k$. Uniqueness on~$P_x$ now identifies the nonunit images with the local layers defining~$w$. Taking the principal cell of each nonunit local layer of~$\psi_x$ (of the whole block for a lower globe) and gluing the resulting maps below~$k$ exhibits~$w\le z$. Thus~$w=b\vee v$, proving~\eqref{eq:joinposet}.

\smallskip
\noindent\emph{The homotopy type.}
Map~$S_k$ to the ordinal sum~$B\oplus V$ by the identity on~$B$ and by~$R$ on~$A$. In this sum every element of~$B$ precedes every element of~$V$. We check the inverse images of principal downsets. Over~$b\in B$ the inverse image has greatest element~$b$. Over~$v\in V$ it is~$B\cup A_v$, where
\begin{equation*}
 A_v=\{a\in A\mid Ra\le v\}\,.
\end{equation*}
For~$a\in A_v$ one has~$Ra\in V$ and~$R(Ra)=Ra$, so~$Ra$ and~$v$ both belong to~$A_v$. The inequalities~$a\ge Ra\le v$ contract~$A_v$. For each~$b\in B$ the subposet of~$A_v$ above~$b$ is contractible by
\begin{equation*}
 a\ \ge\ b\vee Ra\ \le\ b\vee v\,.
\end{equation*}
These are monotone maps into that subposet by leastness and~\eqref{eq:joinposet}. Quillen's Theorem~A first applies to~$A_v\hookrightarrow B\cup A_v$ and then, in its dual form, to~$S_k\to B\oplus V$. Thus the latter induces an equivalence of classifying spaces.

For~$k=r$ the graph has at least one edge. Two maximal cells meet along an $r$-cell by definition of~$r$. In an $r$-layering the shared cell is on the output of the earlier one and the input of the later one. The reachability relation is a partial order by acyclicity. The elements of~$B$ are its nonconstant total preorder extensions, ordered by splitting consecutive classes. Compare~\cite[\S 3]{campion}. We give a direct contraction. The ordered partitions are the faces, ordered by refinement, of the subdivision by equal coordinates of
\begin{equation*}
 \left\{(t_x)\ \middle|\ \sum_x t_x=0,\quad\sum_x t_x^2=1,\quad
              t_x\le t_y\ \text{for each edge }x\to y\right\}.
\end{equation*}
Indeed each partition groups equal coordinates in increasing order, and adjacent groups merge on faces. Thus the order complex is its barycentric subdivision. A linear extension gives a point with all edge inequalities strict. Its antipode violates an inequality, so straight-line contraction to the point followed by normalization is well defined. Hence~$B$ is contractible at~$k=r$. The nerve of an ordinal sum is the join of the nerves, with an empty summand omitted. This proves contractibility of~$S_r$ and then successively of~$S_k$ for~$r<k<d$, since at each later step~$V$ is contractible.
\end{proof}

\renewcommand*{\bibfont}{\small}
\defbibnote{versions}{When a version of a preprint is listed, numbered references to the work use that version.}
\printbibliography[prenote=versions]
\end{document}